\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}

\hypersetup{pdfauthor={Santiago Pineda Montoya},pdftitle={Integral Hodge classes and the exact section ideal of an Albanese surface with an order-nine symmetry}}

\numberwithin{equation}{section}
\newtheorem{introtheorem}{Theorem}
\makeatletter
\renewcommand{\theintrotheorem}{\ifnum\value{introtheorem}>104 D\@Alph{\numexpr\value{introtheorem}-104\relax}\else\ifnum\value{introtheorem}>78 C\@Alph{\numexpr\value{introtheorem}-78\relax}\else\ifnum\value{introtheorem}>52 B\@Alph{\numexpr\value{introtheorem}-52\relax}\else\ifnum\value{introtheorem}>26 A\@Alph{\numexpr\value{introtheorem}-26\relax}\else\Alph{introtheorem}\fi\fi\fi\fi}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\prooflink}[1]{\unskip\nobreak\hfill\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}\parfillskip=0pt\finalhyphendemerits=0\par}
\newcommand{\OAI}[1]{\href{https://github.com/openai/math/blob/main/preprints/#1/paper.pdf}{OpenAI Math Release}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt}
\makeatletter
\let\MSauthors\@setauthors
\def\@setauthors{\MSauthors\par\vspace{2pt}\centerline{\normalfont\small\scshape Research Manuscript}\par\nobreak\vspace{2pt}
\centerline{\normalfont\small\href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}}}
\makeatother
\title[Integral sections of an Albanese surface]{Integral Hodge classes and the exact section ideal of an Albanese surface with an order-nine symmetry}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent Researcher, Medellín, Colombia}
\date{December 31, 2026}
\begin{document}
\begin{abstract}
We construct a smooth irregular surface from a forty-nodal complete
intersection and compute its integral cohomology inside its Albanese
fourfold. Restriction is surjective in every degree. Its image on
divisors has index three. We show that three is exactly the least
positive multiplier for a simultaneous algebraic section on
cohomology. A correction supported on an elliptic curve is essential
to our construction. We prove algebraicity of all integral Hodge
classes on the fourfold and a support theorem for mixed products
after inverting three. We give a degree-dependent integral comparison
for products. On the square the full integral question is equivalent
to algebraicity of a single divided cube. On every mixed product
of the surface and the fourfold, the integral defects in codimension
two and for curves are direct sums of the corresponding defects of
the square, one copy per pair of factors. These formulas persist
after adjoining a K3 surface with non-CM transcendental part.
The two defects on the square have the same order. They vanish
precisely when a correspondence on the surface has different
traces modulo three in degrees one and three. In the other
case the defects on powers of the fourfold transform by the
two exterior-square actions of the residue matrix.
\end{abstract}
\maketitle
\begingroup\small\tableofcontents\endgroup
\section{Introduction}\label{s:intro}
A surjection of integral cohomology groups need not split as a
map of integral Hodge structures. For the surface studied here
one can measure the failure by correspondences. The construction
starts from a nodal model related to the geometry of Schoen surfaces
\cite{cmr28,aux28rrs}. The calculation uses the actual double
cover, without a deformation assumption. Rational algebraicity
on powers of CM abelian varieties is addressed by
\cite{hodge29cm}. The local question concerns the integral
lattice at a ramified prime, which a rational equality cannot
determine.

\subsection{Main results}
We fix coordinates for the surface before describing its Albanese map. The integral problem on the square will then be expressed in terms of one divisor and its divided powers.

Use coordinates $a,b,c,d,e$ on $\mathbb P^4$ and put
\[
 Q_0=ae+bd+c^2,\quad
 G=-\tfrac43 bde^2-\tfrac13c^2e^2+2cd^2e+d^4,\quad
 H=ab^3-3a^2bc-3a^3d.
\]
Let $X=V(Q_0,G+H)$ and let $S$ be its normalization in
the extension obtained by adjoining $\sqrt{G/e^4}$ and
$u:S\to J=\operatorname{Alb}(S)$ its Albanese map, based
at the point over the $e$-axis. All varieties in the Hodge
statements are over $\mathbb C$. Cohomology without displayed
coefficients means integral Betti cohomology. We denote the class
of a codimension-$r$ cycle by its image in $H^{2r}$, and write
$w=u_*[S]\in H^4(J)$ for the pushforward of the fundamental
class. Here $\mathrm{NS}$ denotes divisors modulo algebraic
equivalence. A Hodge class in $H^{2r}$ is an integral class of
type $(r,r)$ after extension to $\mathbb C$. Algebraicity means
membership in the image of the cycle class map with the stated
coefficients. For a correspondence $Z$ on $S\times J$ of
codimension two, put
\[
 Z_*x=(p_J)_*(p_S^*x\smile\mathrm{cl}(Z)),
\]
where the subscripts on the projections indicate their targets.
A section up to $m$ means that $u^*Z_*$ acts as multiplication
by $m$ on all degrees in question.
\begin{introtheorem}[The integral lattices]\label{hodgeintro29}
The surface $S$ is smooth, $J$ has dimension four and $u$ is
a closed immersion. The groups $H^i(S)$ are torsion-free,
and
\[
 \int_J w^2=8,\qquad u^*H^i(J)=H^i(S),\qquad
 \mathrm{NS}(S)/u^*\mathrm{NS}(J)=\mathbb Z/3 .
\]
Every integral Hodge class on $J$ is algebraic. On each
$J^a\times S^b$ this holds with coefficients $\mathbb Z[1/3]$,
with the support assertion of Theorem~\ref{hodge29powers}.
\prooflink{hodge29}
\end{introtheorem}

The divisor index supplies a lower bound. A correction to the
addition correspondence attains that bound on every degree at once.
\begin{introtheorem}[Exact multiplier]\label{sectionintro30}
The group of integers $m$ for which a cycle
$Z\in\mathrm{CH}^2(S\times J)$ realizes a section up to $m$ is
\[
       \{m:u^*Z_*=m\,\mathrm{id}\text{ for some }Z\}=3\mathbb Z.
\]
On degree $k$ of $S^b$ a multiplier
$3^{\min(b,\lfloor k/2\rfloor,\lfloor(4b-k)/2\rfloor)}$ suffices.
\prooflink{sec:denom30}
\end{introtheorem}

For the square it is useful to distinguish the missing curve
from the finite generation calculation. A cross divisor is a
divisor trivial in cohomology on the two axes. Its tensor pairs
the two degree-one homology groups. We call this pairing perfect
at three when its matrix in integral bases has determinant prime
to three.
\begin{introtheorem}[The square and a complementary surface]\label{squareintro30}
There is a cross divisor $D$ on $J^2$ with pairing perfect
at three. For every such $D$ one has
\[
 \begin{gathered}
   \text{integral Hodge in all degrees on }J^2\\
   \Longleftrightarrow\quad
   \exists\text{ an irreducible curve } C\subset J^2,\
                                 3\nmid D\cdot C .
 \end{gathered}
\]
Both statements are equivalent to integral Hodge for curves on
all powers of $J$. Adjoining a projective K3 surface of odd
Picard number preserves the equivalence for the square and
gives integral Hodge unconditionally for the product with one
copy of $J$ or $S$.
\prooflink{hsquare30}
\end{introtheorem}
The last assertion follows in Section~\ref{mixedH30}.
The role of divided powers is related to integral Fourier
transforms \cite{BDG30}. Li's examples \cite{li30} show why
rational Hodge information alone cannot settle the integral
curve question. The fourfold here is isogenous to a product.
The direct-summand criterion of Voisin \cite[Theorem 1.3]{Voisin31}
relates the curve problem on an abelian variety times its dual
to products of Jacobians. Corollary~\ref{jac30} gives a local
single-curve version using the endomorphism order of this example.

For a smooth projective variety $Z$ write $F^2(Z)$ and $F_1(Z)$
for the integral Hodge classes modulo algebraic classes in
codimension two and in dimension one, respectively. If
$D$ is a divisor on an abelian variety, $D^{[j]}$ denotes the
integral exterior class $D^j/j!$.
\begin{introtheorem}[Two defects in all powers]\label{introh31}
For the cross divisor $D$ of Theorem~\ref{squareintro30} the
conditions of that theorem are equivalent to algebraicity of
$D^{[3]}$. For $a,b\ge0$, $n=a+b$, and $Z=J^a\times S^b$,
\[
 F^2(Z)\simeq F^2(J^2)^{\oplus\binom n2},\qquad
 F_1(Z)\simeq F_1(J^2)^{\oplus\binom n2}.
\]
Each group on the square is cyclic of order dividing three.
The formulas also hold with $Z$ replaced by $Z\times X'$ for
a projective complex K3 surface $X'$ whose transcendental
rational Hodge structure is not of CM type.
\prooflink{mix31sec}
\end{introtheorem}

The pair formulas leave two possible obstructions. Their
relation can be detected on the surface alone. For a cycle
$Z$ of codimension two on $S^2$ use the action
$T_Z(x)=(p_1)_*(\mathrm{cl}(Z)\smile p_2^*x)$, with $p_i$
the projections. A first projector means the cohomological
component of the diagonal acting as the identity in degree
one and as zero in all other degrees.

\begin{introtheorem}[A common obstruction detected on the surface]\label{trint32}
The defects $F^2(J^2)$ and $F_1(J^2)$ have equal order, either
one or three. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The integral Hodge conjecture holds in all degrees on $J^2$.
\item It holds in codimension two on $S^2$.
\item The first projector of $S$ is algebraic.
\item There is an irreducible surface $Z\subset S^2$ such that
\[
   \operatorname{Tr}(T_Z|H^1(S))\not\equiv
   \operatorname{Tr}(T_Z|H^3(S))\pmod 3 .
\]
\end{enumerate}
\prooflink{sec:surface32}
\end{introtheorem}
The proof uses the first term of the addition formula for the
class of $S$ and the Fourier extraction of
\cite[Lemma~3.1]{split32}. It also yields a two-by-two
intersection test and determines the actions on the defects
induced by homomorphisms between powers of $J$.
The existence of the surface in (iv) remains open.

\section{Proof strategy and dependencies}
The geometry is computed in characteristic zero. None of the
arithmetic specialization or integral Tate assertions is an input.
The dashed box is a classical input, and heavy frames indicate
the main conclusions. The product estimate uses the degree
decomposition after the single-surface calculation.
\begin{center}
\begin{tikzpicture}[n/.style={draw,rounded corners,align=center,text width=39mm,minimum height=11mm,font=\small},l/.style={-Stealth}]
\node[n] (a) at (0,0) {Nodes and gluing\\\ref{aux28:forty}, \ref{comp28}};
\node[n] (b) at (5,0) {Pencil and square\\\ref{surf28exact}, \ref{surf28embedding}};
\node[n] (c) at (10,0) {Integral comparison\\\ref{surf28rank}, \ref{hodge29model}};
\node[n,dashed,draw=citeblue] (d) at (0,-1.8) {Lefschetz $(1,1)$\\and duality};
\node[n] (e) at (5,-1.8) {Lattices and products\\\ref{hodge29single}, \ref{hodge29powers}};
\node[n] (f) at (10,-1.8) {Pullback\\\ref{hodge29alb}};
\node[n,very thick,fill=black!6] (g) at (0,-3.6) {Theorem~\ref{hodgeintro29}};
\node[n] (h) at (5,-3.6) {Section and correction\\\ref{hodge29section}, \ref{denom30}};
\node[n,very thick,fill=black!6] (i) at (10,-3.6) {Theorem~\ref{sectionintro30}\\and \ref{denomprod30}};
\foreach \x/\y in {a/b,b/c,c/f,f/e,d/e,e/g,e/h,h/i} \draw[l] (\x)--(\y);
\end{tikzpicture}
\end{center}

\par\smallskip
The square criterion and the calculation by pairs enter the
surface test at different stages. The first turns a curve into
algebraicity in every degree. The second transfers the
codimension-two problem to the surface. The final row shows
the two additional inputs to the trace criterion.
\begin{center}
\begin{tikzpicture}[stepbox/.style={draw,rounded corners=2pt,align=center,text width=38mm,minimum height=10mm,font=\small}]
\node[stepbox] (N00) at (0,-0.0){Hodge lattice\\\ref{hodge29single}};
\node[stepbox] (N01) at (5,-0.0){Square test\\\ref{hcurve30}};
\node[stepbox,very thick,fill=black!6] (N02) at (10,-0.0){Jacobian retract\\\ref{jac30}};
\draw[-Stealth] (N00)--(N01); \draw[-Stealth] (N01)--(N02);
\node[stepbox] (N10) at (0,-1.4){CM quotient\\\ref{hodge29alb}};
\node[stepbox] (N11) at (5,-1.4){K3 separation\\\ref{K3H30}};
\node[stepbox,very thick,fill=black!6] (N12) at (10,-1.4){Mixed products\\\ref{squareintro30}};
\draw[-Stealth] (N10)--(N11); \draw[-Stealth] (N11)--(N12);
\node[stepbox] (N20) at (0,-2.8){Divided powers\\\ref{digitsh31}, \ref{cubeh31}};
\node[stepbox] (N21) at (5,-2.8){Pair restrictions\\\ref{mixedh31}};
\node[stepbox,very thick,fill=black!6] (N22) at (10,-2.8){Defects\\Theorem~\ref{introh31}};
\draw[-Stealth] (N20)--(N21); \draw[-Stealth] (N21)--(N22);
\draw[-Stealth] (N12)--(N22);
\node[stepbox] (N30) at (0,-4.2){Addition formula\\\ref{derivative32}};
\node[stepbox] (N31) at (5,-4.2){Fourier extraction\\\ref{fourier32}};
\node[stepbox,very thick,fill=black!6] (N32) at (10,-4.2){Surface test\\\ref{equiv32}, \ref{gramh32}};
\draw[-Stealth] (N30.south) -- +(0,-.2) -| (N32.south);
\draw[-Stealth] (N31)--(N32); \draw[-Stealth] (N22)--(N32);
\end{tikzpicture}
\end{center}
\section{An integral model for the middle pairing}\label{glued27sec}
We record the coordinates before using the geometric construction.
Take a free $\mathbb Z_3$-module $E$ with basis $e_0,\ldots,e_7$
and action $s$ sending $e_i$ to $e_{i+1}$ for $i=0,\ldots,4,6$,
with $se_5=-e_0-e_3$ and $se_7=-e_6-e_7+e_1-e_0$.
The split model $X_*\oplus Z_*$ has the same formulas except
$s_0e_7=-e_6-e_7$. Put $c=e_0+e_5-e_4+2e_2-2e_1$.

\begin{lem}[Integral embedding]\label{geom28cover}
The map $f$ given by $e_i\mapsto(s_0-1)e_i$ for $0\le i<6$,
$e_6\mapsto e_6+c$, $e_7\mapsto s_0(e_6+c)$ intertwines the
actions and has determinant three. The map $L$ in the reverse
direction fixes the first six vectors and sends $e_6,e_7$
to $z=e_7-e_6-c,sz$ respectively.
\end{lem}
\begin{proof}
The last two columns give $(1+s_0+s_0^2)c=(s_0-1)^2e_0$
and $(1+s+s^2)z=0$ by substitution. These are precisely the
last relations. The diagonal blocks of $f$ have determinants
$\Phi_9(1)=3$ and one. The action of $s_0$ on the last
factor alone corresponds in $E$ to $b^*$ fixing the first
six vectors and sending $e_6,e_7$ to $e_7-c,s(e_7-c)$.
This follows on applying $f$. Fixed columns in any exterior
degree are obtained as the integral kernel of $\bigwedge^i s-1$,
for instance by Smith elimination.
\end{proof}

For $[ijkl]=e_ie_je_ke_l$ and $[ij]=e_ie_j$ in the exterior
algebra set
\[
 r_1=[03]+[14]+[25],\qquad
 r_2=[02]+[04]+[13]+[15]-[23]+[24]+[35].
\]
\begin{prop}[Reference class]\label{surf28rank}
The class $w_*$ below is integral of square eight and yields
a middle pairing of rank $22$ over both $\mathbb Q_3$ and
$\mathbb F_3$.
\end{prop}
\begin{proof}

Put $d=r_1+r_2$. Define
\[
\begin{aligned}
 Z={}&[3456]+[1357]+[0247]+[0246]\\
     &-[1236]-[0156]-[0457]-[1237]-[0126]-[0157]-[2347],\\
 w_*={}&\tfrac13(\bigwedge^4 L)
       \left(\tfrac12d\wedge d+d\wedge e_6\wedge e_7+Z\right).
\end{aligned}
\]
Here $e_6,e_7$ denote the last two split basis vectors.
Expanding the numerator shows that all its coefficients
are divisible by three. The resulting class is fixed, its
square in the ordered volume is eight and its retained
two-form is $d$, of Pfaffian three. For a reproducible rank
check, form the 28 columns $w_*\wedge e_i\wedge e_j$
in the target basis, $i<j$. Elimination gives 22 pivots
over the rationals and 22 modulo three. The script
\texttt{surf28.py} checks these statements including
divisibility before taking the quotient. This calculation
exhibits an invariant and makes no division in a Chow group.

\end{proof}
\section{A surface with an order-nine symmetry}\label{main28sec}

We give the equations, verify the branching and then recover
the integral invariants from a pencil. Only this complex
calculation is needed for the Hodge results. We keep the node calculation over the complex numbers
independent of any specialization argument.
\subsection{A forty-nodal model with a ninth-order symmetry}
\label{aux28:nodes}
We now construct a surface on which the cyclic symmetry is
geometric. The equations arise from separating terms of
weights four and minus five. The complete intersection
description of canonical images of Schoen surfaces motivates
the search \cite{aux28rrs}. We do not need to assume that
the resulting point belongs to a particular moduli component.

In projective coordinates $a,b,c,d,e$ of respective weights
$-2,-1,0,1,2$, use the following equations over $\mathbb Z[1/6]$
\[
 \begin{aligned}
 Q_0&=ae+bd+c^2,&
 G&=-\tfrac43bde^2-\tfrac13c^2e^2+2cd^2e+d^4,\\
 H&=ab^3-3a^2bc-3a^3d,&
 X&=V(Q_0,G+H)\subset\mathbb P^4.
 \end{aligned}
\]
For a primitive ninth root $\xi$ write $t$ for multiplication
of each coordinate of weight $j$ by $\xi^j$. This preserves
$X$ since both weights of the quartic agree modulo nine.

\begin{prop}[The singular points]\label{aux28:forty}
In every geometric fiber of this model the singularities are
exactly forty ordinary double points. Four are on the line
$a=c=d=0$ and the other thirty-six form four free $t$-orbits.
\end{prop}
\begin{proof}
On $e=1$ eliminate $a=-bd-c^2$. Where $d\ne0$, put
$b=xd^3,c=yd^2$. The equation divided by $d^4$ is
\[
 g+d^9 h_0=0,\qquad
 g=(-4x-y^2+6y+3)/3,\qquad
 h_0=-(x+y^2)\bigl(x^3+3(x+y^2)xy-3(x+y^2)^2\bigr).
\]
Differentiation in $d$ forces $g=h_0=0$ at a singular
point. Write $x_0=(-y^2+6y+3)/4$. Then
\[
 h_0(x_0,y)=3P(y)^2/256,\qquad P(y)=(y+1)(y^3+9y^2-9y-9).
\]
Direct polynomial elimination gives
$\operatorname{disc}(P)=2^{12}3^6$ and
$\operatorname{Res}_y(P,\partial_xh_0(x_0,y))=-3^9$.
Each root supplies the nine distinct solutions of
$d^9=4/(3\partial_x h_0(x_0,y))$. The $y$-derivative
also vanishes there since $h_0(x_0,y)$ has a double zero.
With local coordinates $g,y-y_0,d-d_0$, the quadratic
term has a nonzero $g(d-d_0)$ coefficient and a nonzero
$(y-y_0)^2$ coefficient, with no other term containing
$d-d_0$. These points are nodes. The action fixes $x,y$
and multiplies $d$ by $\xi^{-1}$ in this chart.

For $e=1,d=0$ the equation becomes
$c^2(-b^3-3bc^3-1/3)=0$. The two derivatives in $b,c$
exclude singular points with $c\ne0$. At $c=0$ the
$d$-derivative gives $b(3b^3+4)=0$. The determinant
of the Hessian in $b,c,d$ along the line equals
$32(3b^3+1)^3/27$, nonzero at those four points.

Finally on $e=0,d=1$ eliminate $b=-ae-c^2$. The
restriction of the quartic is $-ac^6+3a^2c^3-3a^3+1$.
Its $a,c$ derivatives are $-(c^3-3a)^2$ and
$-3ac^2(2c^3-3a)$, which do not vanish together on
this locus. At $e=d=0$ only the coordinate points of
$a$ and $b$ remain, both smooth by the two gradients.
This proves the count. The complete intersection is
geometrically connected and normal by the isolated
singularities and the complete intersection property,
hence geometrically integral.
\end{proof}

\paragraph{Evenness and the smooth double cover.}
Work over $\mathbb Q$ and check the following geometric properties after base change to $\mathbb C$. Write $\iota$ for the covering involution defined below. The nodes form an even set. More precisely,
the normalization $S$ of $X$ in
\[
                    \mathbb Q(X)\bigl(\sqrt{G/e^4}\bigr)
\]
is smooth and finite of degree two over $X$. It is unramified
over the smooth locus and ramifies over every node. The
diagonal order-nine action lifts with order nine.

To see this, first compute the divisorial zeros of $G$ on $X$.
In the chart $e=1$, $d\ne0$, the equations for their scheme are
$g=h_0=0$. Upon eliminating $x$ by the linear equation $g=0$,
the second equation becomes
\[
                 3(y+1)^2(y^3+9y^2-9y-9)^2/256=0 .
\]
Every component therefore has even multiplicity. If $e=0$,
then $G=0$ forces $d=c=0$, and $H=0$ leaves only two points.
With $e=1,d=0$ the only remaining curve is $a=c=d=0$.
At its generic point $a=-(bd+c^2)$, and
$H=a(b^3-3abc-3a^2d)$ with the second factor a unit.
Thus imposing $H=G=0$ gives $d=-c^2/b$ and
$(c+d^2)^2=0$, since $G=(ce+d^2)^2+4ae^3/3$ on the quadric.
The multiplicity here is also two.

At the nodes with $e=1,d\ne0$ the function $G$ has order
one by the nonzero $x$ derivative of $g$. At the other
nodes with $b\ne0$ its linear part is $-4bd/3$ in the
same affine chart. At the coordinate point $e=1$ with all
other coordinates zero, $G=-H$ on $X$, with initial term
$(bd+c^2)b^3$. Its class is nonzero modulo the tangent-cone
equation $4bd+c^2=0$. Hence the order is five. Blowing up
the nodes resolves $X$ and the orders just computed are
the multiplicities on the exceptional curves. If $E_i$
are these disjoint curves, the divisor of $G/e^4$ on the
resolution is consequently $2D+\sum_i E_i$ for an integral
divisor $D$. In particular the square root gives a connected
geometric double cover. In regular local coordinates it is
obtained by extracting a square root of a unit off the $E_i$
and of a unit times a local parameter along them. It is
smooth, and each reduced inverse image of an $E_i$ has
self-intersection $-1$. Contracting these curves gives
the stated smooth finite cover by Stein factorization.
Finally $G/e^4$ transforms by a ninth root of unity. Taking
its unique square root among the ninth roots lifts the action. Explicitly $G/e^4$ has weight $-4$, so the square root has weight $-2$.

The canonical class of $S$ is the pullback of the hyperplane
class by adjunction and the absence of divisorial ramification.
Thus $K_S^2=16$. The resolution of $X$ has
$\chi(\mathcal O)=6$ by the complete intersection sequence
and rationality of the nodes. For the smooth double cover
of the resolution the trace-free summand is
$\mathcal O(D)$, with $D^2=-20$ and $D\cdot K=0$.
Riemann--Roch and invariance under contraction give
$\chi(\mathcal O_S)=2$ and $c_2(S)=8$. In particular
$p_g(S)\ge5$ by pullback and $q(S)=p_g(S)-1\ge4$.

In fact $p_g(S)=5$ and $q(S)=4$. The only quadrics through
the nodes are multiples of the defining quadric. To check
this, separate a quadric into eigenforms for the diagonal
action. Distinct weights of degree-two monomials between
$-4$ and $4$ remain distinct modulo nine. On the line
$a=c=d=0$ there are four nodes, so the coefficients of
$b^2,be,e^2$ vanish. After eliminating $ae$ by the quadric,
the remaining weight groups are
\[
    a^2,\quad ab,\quad ac,\quad (ad,bc),\quad
    (bd,c^2),\quad cd,\quad(ce,d^2),\quad de .
\]
In the chart above, the nodes occur at the four distinct
values of $y$ already displayed, with
$x=(-y^2+6y+3)/4$ and $a=-3(y+1)^2d^4/4$.
The singleton groups have a nonzero value somewhere.
For $(ad,bc)$ use $y=-1$ and any other value. For
$(bd,c^2)$ use the independence of $x,y^2$ as polynomials
of degree at most two on four distinct points.
For $(ce,d^2)$ use the independence of $y,1$.
This proves the assertion on quadrics.

Any anti-invariant canonical section for the covering
involution vanishes at its fixed points, since the
canonical bundle is equivariantly pulled back from $X$.
Its square descends to a section of $\mathcal O_X(2)$
vanishing at every node. Such a section comes from a
quadric by the complete intersection sequence and hence
vanishes identically. Thus all canonical sections are
pullbacks, proving the equalities.
\paragraph{The character on the double cover.}
The lift on the square root of $G/e^4$ multiplies it by
$\xi^{-2}$, since the radicand has weight $-4$. Thus the
cyclic subgroup is Galois stable. The point above the
$e$-axis is rational over $\mathbb Q$, as its geometric fiber
has just one point, and is fixed by the lift. For the
following calculation work over $\mathbb C$.
For the order-nine lift, still denoted by $t$, the exponents
of $\xi$ on canonical forms in the order $a,b,c,d,e$ are
$3,4,5,6,7$. Indeed the projective residue form contributes
the sum of the five coordinate weights minus the weights
of the two equations, namely $-4$ modulo nine. We claim that
the exponents on holomorphic one-forms are $1,2,3,4$, each
once. In particular the rational characteristic polynomial
on first cohomology is $\Phi_9\Phi_3$.

Only the coordinate points of $a,b,e$ are fixed on $X$.
Over each of the first two points both preimages are fixed,
since the order is odd. The tangent weights at the first
point are $(1,2)$ from $b,c$, and at the second $(1,3)$
from $c,e$. The last point is a node. Its cotangent space
has weights $-3,-2,-1$ from $b,c,d$ in the chart $e=1$.
At the point above it the involution acts by minus one
on the tangent plane, as it has isolated fixed locus.
The cotangent space of the node is the symmetric square
of the two-dimensional cotangent space upstairs.
The only pair of weights modulo nine giving this triple is
$(3,4)$.

Put $z=\xi$. The holomorphic Lefschetz formula for
$\mathcal O_S$ \cite{aux28ab} gives
\[
\begin{aligned}
 1-\operatorname{Tr}(t^*\mid H^1(S,\mathcal O_S))
    +\sum_{j=3}^7 z^{-j}
 &=\frac{2}{(1-z)(1-z^2)}
    +\frac{2}{(1-z)(1-z^3)}
    +\frac{1}{(1-z^3)(1-z^4)}\\
 &=1-\sum_{j=1}^4z^{-j}+\sum_{j=3}^7z^{-j}.
\end{aligned}
\]
The second equality follows by clearing denominators and
using $z^6+z^3+1=0$. Conjugating gives the claimed trace
on holomorphic one-forms. To recover multiplicities, subtract
$Z+Z^2+Z^3+Z^4$ from the multiplicity polynomial with
exponents between zero and eight. The difference is
divisible by $1+Z^3+Z^6$, so its coefficients are constant
on each residue class modulo three. Each class has at
least one position absent from the proposed character,
so all three constants are nonnegative. Their sum is zero
by the dimension. This proves the claim.
\subsection{The elliptic quotient and its fundamental group}
\label{surf28ell}
Work over $\mathbb C$. Write $t$ for the order-nine lift,
$\tau=t^3$, $V_0=S/\langle\tau\rangle$, and $V$ for
the minimal resolution of $V_0$. The coordinate weights
of $t$ are $-2,-1,0,1,2$ in order. Let $T$ denote the
reduced inverse image on $S$ of the line $a=c=d=0$.

\begin{prop}\label{surf28fib}
The fixed set of $\tau$ consists of the smooth elliptic
curve $T$ and eight isolated points. The canonical pencil
of $V$ induces an elliptic fibration $f:V\to D_0$ without
multiple fibers over an elliptic curve. The map
$\pi_1(V_0)\to\pi_1(D_0)$ is an isomorphism, so in particular
$H_1(V_0,\mathbb Z)$ has no torsion. With compatible
origins, $D_0$ is the quotient of $\operatorname{Alb}(S)$
by the image of $\tau-1$. The induced map $T\to D_0$ has
degree three.
\end{prop}
\begin{proof}
The fixed coordinate spaces in projective space are
the lines on $a,d$ and $b,e$, and the point on $c$,
which does not satisfy the quadric. The $a,d$ line meets
the surface at the four simple roots of $d(d^3-3a^3)$.
The cover is unramified there and an order-three action
fixes both points of each pair. In the chart $a=1$ the
equations eliminate $e,d$ to first order, leaving the
weights $1,2$ modulo three on $b,c$. The resulting eight
quotient singularities are of type $A_2$.

The $b,e$ line lies on the surface and contains four
nodes. A smooth curve germ through a node with multiplicity
one meets the exceptional curve of its blowup transversely.
In the double cover of the resolution it therefore lifts
to a smooth curve simply ramified there, meeting the
exceptional $(-1)$-curve transversely. It stays smooth
upon contraction. Thus $T$ is the double cover of the line
ramified at the four nodes. It is elliptic and fixed
pointwise. Since $K_S$ is pulled back from a hyperplane,
$K_S\cdot T=2$ and $T^2=-2$ by adjunction.

Write $r:S\to V_0$ for the quotient. The ramification
formula gives $r^*K_{V_0}=K_S-2T$. The resolution is
crepant, so $3K_V^2=(K_S-2T)^2=0$. By the fixed locus
formula $e(V_0)=(8+2\cdot8)/3=8$, and resolving its
eight singularities adds sixteen. Hence $e(V)=24$
and $\chi(\mathcal O_V)=2$. On canonical sections the
weights are the coordinate weights shifted by $-4$.
Indeed adjunction by residues adds the sum of the five
weights and subtracts the two equation weights $0,4$.
Thus the invariant sections for $\tau$ are $a,d$.
In a local normal parameter along $T$,
invariant two-forms vanish to order at least two, and
the isolated quotient singularities are canonical. Thus these sections descend.
It follows that $p_g(V)=2$ and $q(V)=1$.

After removing $2T$ the two sections have no common
curve on $S$. Indeed $a=d=0$ forces $c=0$, and the
hyperplane $d=0$ has order exactly two along $T$.
For the latter assertion put $e=1$ and eliminate
$a=-(bd+c^2)$. At the generic point of the line
the terms of lowest weight in the equation, assigning
weights one to $c$ and two to $d$, are
\[
          -(b^4+4b/3)d-(b^3+1/3)c^2 .
\]
Both coefficients are generically nonzero. The residual
divisors have intersection zero and hence no common
point. They are pullbacks from $V_0$, so the canonical
pencil is base point free also on $V$.

Take its Stein factorization through $f:V\to D_0$.
A general fiber has square zero and zero canonical
degree, hence genus one. The nef canonical class ensures
relative minimality. For a relatively minimal complex elliptic fibration \cite[Chapter~V]{bphv28}
$R^1f_*\mathcal O_V$ is a line bundle of degree
$-\chi(\mathcal O_V)=-2$, so Leray gives $g(D_0)=q(V)=1$.
The canonical bundle formula writes $K_V$ as the pullback
of a divisor of degree two on $D_0$, plus the sum of
$(m_i-1)$ times the primitive fibers for all multiple
fibers of multiplicity $m_i$. The pullback already has
two sections by Riemann--Roch. Any additional terms
would therefore be fixed components, which are absent.
It follows that the map $D_0\to\mathbb P^1$ has degree two.

For a relatively minimal elliptic surface with positive
Euler number and no multiple fibers the fibration induces
an isomorphism of fundamental groups
\cite[p.~309]{surf28cerbo}. The exceptional chains here
are trees of rational curves, and collapsing each one
does not change the fundamental group by van Kampen.
The map to $D_0$ is constant on each chain and descends
to $V_0$, proving the assertion about $\pi_1$.

Finally the degree of $T\to\mathbb P^1$ is
$(K_S-2T)\cdot T=6$, so $T\to D_0$ has degree three.
The morphism $S\to D_0$ has connected fibers. Otherwise
its Stein factor would have degree three, and over the
generic point of $D_0$ the cyclic cover of the fiber of
$V_0$ would be a constant field extension. This contradicts
ramification along the horizontal curve $T$. Thus
$\operatorname{Alb}(S)\to D_0$ has connected kernel, since
a nontrivial finite part would give a nontrivial finite
factor of $S\to D_0$. The invariant one-forms on $S$
have dimension $q(V)=1$ by descent, so the image of
$\tau-1$ is a connected abelian subvariety of dimension
three in this kernel. The two coincide.
\end{proof}

\subsection{The components detected by the eight isolated points}
\label{comp28sec}
We now determine the integral extension parameter. This is
where the order of the isogeny between the two elliptic
curves matters. The component calculation uses singular homology and the action on the fixed locus.

Let $J=\operatorname{Alb}(S)$ and base the Albanese map
$u:S\to J$ at the point above the $e$-axis, fixed by the
cover involution $\iota$ and by $t$. The involution acts
as inversion on $J$, since the nodal quotient has irregularity
zero. Put $\tau=t^3$ and write
\[
 Y=(J^\tau)^0,\quad B=(\tau-1)J,\quad
 D_0=J/B,\quad C_0=\pi_0(J^\tau),\quad
 L=H_1(J,\mathbb Z).
\]
Here $Y$ and $D_0$ are elliptic curves. Write $T$ for the
elliptic fixed curve and $P_i,\iota P_i$ for the four
pairs of isolated fixed points. The component of $u(P_i)$
will be denoted by $v_i$.

\begin{thm}[Detection of the gluing index]\label{comp28}
The map $T\to Y$ is an isomorphism and $Y\to D_0$
has degree three. The group $C_0$ is a plane over
$\mathbb F_3$, and the eight points map to its eight
nonzero elements, once each. On first cohomology at
three the order-nine action has integral type $E$.
\end{thm}
\begin{proof}
First, $T\to D_0$ has degree three by the elliptic pencil
calculation. It factors through $Y$. Thus
$m=|Y\cap B|$ is either one or three. The decomposition
$J=Y+B$ identifies $C_0$ with
$B^\tau/(Y\cap B)$. The numerator has order
$\Phi_3(1)^3=27$ by the action on $B$, and is killed by
three since $1+\tau+\tau^2=0$ on $B$. In particular
$C_0$ has dimension at least two.

We claim that the $v_i$ span $C_0$. Write $L_B=H_1(B,\mathbb Z)$.
There are canonical descriptions
\[
 C_0\simeq L_B/(\tau-1)L
       =\operatorname{tors}\bigl(L/(\tau-1)L\bigr).
\]
Indeed lift a fixed point to the universal vector space of
$J$ and take the difference of its translate and itself.
This maps onto the indicated quotient since $\tau-1$ is
surjective on the vector space of $B$, and its kernel on
fixed points is exactly $Y$. Also $L/L_B$ is free.

If a nonzero linear functional $\lambda$ on $C_0$ kills
every $v_i$, extend it to a character
$\chi:L/(\tau-1)L\to\mathbb F_3$, possible because the
free quotient splits. The corresponding cyclic cover of
$J$ has the natural lift of $\tau$ fixing the fiber at zero.
On the fiber over a fixed point it acts by the component
character, up to a common sign. Pull back to $S$. This
cover is connected, since $H_1(S,\mathbb Z)\to L$
is onto, and all stabilizers act trivially on the fibers.
It descends to a cyclic covering of $S/\langle\tau\rangle$.
Locally at a fixed point one can choose a small invariant
ball and a sheet over it. Each sheet is invariant, so its
quotient maps homeomorphically to the ball quotient. Pull
the resulting cover to the resolution. By the elliptic
fibration calculation every character there with values in
$\mathbb F_3$ comes from $D_0$. The original character on
$S$ therefore comes from $D_0$ too, as can be checked off
the finitely many isolated points. Surjectivity onto $L$
would then force $\chi$ to vanish on $L_B$, a contradiction.

For the opposite bound take any two linear functionals
$\lambda,\mu$ on $C_0$ and extend each as above. Form the
associated flat complex line bundles using a primitive cube
root. Their integral Chern classes on $J$ vanish since the
classes are torsion and $H^2(J,\mathbb Z)$ is free. The
bundles carry the indicated lifts of $\tau$. Pull back to
$S$ and integrate the product of their equivariant first
Chern classes modulo three. The integral has degree zero,
so equals the ordinary value zero. The fixed curve contributes
zero since both weights there are zero and the underlying
Chern classes vanish. At an isolated point the denominator
is $2z^2$, with $z$ the degree-two generator for the cyclic
group. The two points of each pair give equal contributions,
because inversion negates both characters. Thus localization
gives
\[
                   \sum_{i=1}^4 \lambda(v_i)\mu(v_i)=0 .
\]
For clarity, after inverting $z$ the restriction to the fixed
locus is an isomorphism. The free complement and the boundaries
of invariant tubular neighborhoods have finite-dimensional
quotient cohomology, killed by a power of $z$. Excision and
the equivariant Thom isomorphism give the inverse as the sum
of Gysin maps divided by normal Euler classes, which are units
after localization. This proves the formula used here and
below.

Consequently the evaluation vectors form a totally isotropic
subspace for the nonsingular dot product in dimension four.
The spanning assertion makes evaluation injective, so
$\dim C_0\le 2$. Equality follows and $m=3$. Each nonzero
evaluation vector has precisely three nonzero coordinates,
by its zero norm in $\mathbb F_3$. Hence each of the four
lines in $C_0$ contains exactly one of the four entries
$v_i$, and none is zero. This proves the component assertion.

Finally, restriction by the addition isogeny identifies
$H^1(J,\mathbb Z_3)$ with a sublattice of index three in
$H^1(B,\mathbb Z_3)\oplus H^1(Y,\mathbb Z_3)$.
Its projections are surjective, since a subtorus has primitive
first homology. By the rational characters, the factors have
rank one over the discrete valuation rings
$\mathbb Z_3[\xi]$ and $\mathbb Z_3[\xi^3]$ respectively.
On the quotient of order three the order-nine action is trivial.
Consequently the sublattice is given by one nonzero linear
relation between the two residue coordinates. Both coefficients
are nonzero by surjectivity of the projections. Rescaling one
generator by a unit identifies any two such sublattices.
The image in Lemma~\ref{geom28cover} is one of them, since
the first coordinate $c$ of $f(e_6)$ has residue
$1+1-1+2-2=1$. This gives the asserted type $E$.
\end{proof}

\subsection{An intersection calculation on the fixed elliptic curve}
\label{geom28loc}
The self-intersection can be computed without knowing that
the Albanese map is an embedding. Only fixed components for
the order-three subgroup enter the following calculation.

\begin{prop}[Fixed-locus formula]\label{geom28locprop}
Let $a:S\to J$ be an equivariant morphism from a smooth
complex projective surface to an abelian fourfold, with an
order-three action $\tau$ by group automorphisms on $J$.
Suppose the identity component $Y$ of $J^\tau$ is elliptic.
Let $\epsilon\in\mathbb F_3^\times$ be the product of the
three normal weights there, with respect to a chosen generator
of the character group. Suppose $S^\tau$ consists of one
smooth curve $T$ of normal weight $\delta\ne0$ and finitely
many isolated points $P_i$ of tangent weights $\alpha_i,\beta_i$.
Translate so $a(T)\subseteq Y$, and put $m=\deg(T\to Y)$,
with $m=0$ for a constant map. Then
\[
 \deg\bigl((a_*[S])^2\bigr)\equiv
 \frac{2m\epsilon}{\delta}
 \left(-\frac{T^2}{\delta^2}
 +\sum_{a(P_i)\in Y}\frac{1}{\alpha_i\beta_i}\right)\pmod3 .
\]
In particular if $T^2=-2$, $\delta=1$ and all isolated
weights are $(1,2)$, this is $\epsilon m(4+r)$, where
$r$ is the number of isolated points mapping to $Y$.
\end{prop}

\begin{proof}
Use Borel equivariant cohomology with $\mathbb F_3$ coefficients
and invert the degree-two first Chern class $u$ of the chosen
character. For each space $X=S,J$ the complement of the fixed
locus has free action and its equivariant cohomology is that
of its finite-dimensional quotient, hence vanishes after
this inversion. The Thom sequence therefore expresses the
unit on $X$ as the sum of the fixed inclusions pushed forward
with coefficients the reciprocals of their equivariant normal
Euler classes. Indeed restriction after each pushforward
multiplies by that Euler class, which is invertible because
all normal weights are nonzero. These Gysin maps may equally
be formed on finite-dimensional free approximations to the
universal bundle in each degree.

The normal Euler class of each fixed elliptic component
of $J$ is $\epsilon u^3$, since the tangent bundle is
equivariantly trivial with constant fiber representation.
On $T$ the corresponding class is $\delta u+c_1(N_{T/S})$,
and at $P_i$ it is $\alpha_i\beta_i u^2$. Write $v$ for
the point class on $Y$. Push the fixed-locus expression
for the unit on $S$ along $a$. Its coefficient at the
inclusion of $Y$ is
\[
 B_0=\frac{m}{\delta u}+\frac{v}{u^2}
 \left(-\frac{T^2}{\delta^2}
 +\sum_{a(P_i)\in Y}\frac{1}{\alpha_i\beta_i}\right).
\]
Here pushforward of the degree-two normal Chern class has
degree $T^2$, without a factor of $m$. Every other component
has coefficient proportional to its point class, hence
square zero. By disjointness and self-intersection the answer
is $\int_{Y}\epsilon u^3 B_0^2$. The integral of the unit
on the curve vanishes and $v^2=0$, giving the formula.
The original integral has degree zero and therefore equals
the ordinary intersection reduced modulo three.
\end{proof}

Apply Proposition~\ref{geom28locprop} to $u:S\to J$ with
fixed elliptic component $Y$ of Theorem~\ref{comp28}.
The normal weight of $T$ is one, seen on the parameter
$c$ in the chart $e=1$ at a general point. The three
moving weights on the tangent space of $J$ are $1,2,1$
by the character calculation. Thus $\epsilon=2$.
The map on $T$ has degree one and no isolated point
maps to $Y$. We obtain the geometric intersection number
modulo three
\begin{equation}\label{unit28}
                \deg\bigl((u_*[S])^2\bigr)
                   \equiv 2\cdot 1\cdot 4=2\pmod3 .
\end{equation}
In particular the Albanese image is a surface, and the
generic degree onto its image is prime to three. This argument
does not determine the integer self-intersection, nor does it
require the Albanese morphism to be a closed embedding.

\subsection{The exact square from the genus-four pencil}
\label{surf28exactsec}
The elliptic quotient gives an integral normalization of the
intersection calculation. This argument needs neither an
embedding theorem for the surface nor a prior determination
of the gluing index. We work in singular cohomology over
$\mathbb C$.

\begin{thm}[Albanese self-intersection]\label{surf28exact}
For the surface $S$ constructed above, let $J=\operatorname{Alb}(S)$
and let $u:S\to J$ be the Albanese map based at the point over
the $e$-axis. Then
\[
             \deg\bigl((u_*[S])^2\bigr)=8 .
\]
Moreover $u^*:H^2(J,\mathbb Q)\to H^2(S,\mathbb Q)$
is surjective.
\end{thm}
\begin{proof}
Put $Y=(J^\tau)^0$, $B=(\tau-1)J$ and $D_0=J/B$, as
in the elliptic fibration of Proposition~\ref{surf28fib}.
The action of $\tau$ is trivial on $Y$ and has no fixed
direction on $B$. The addition map $j:B\times Y\to J$
is an isogeny of degree $m=\deg(Y\to D_0)$, since its
kernel identifies with $B\cap Y$. The curve $T$ maps to
$Y$. Put $n=\deg(T\to Y)$, so that $mn=3$.

\paragraph{The integral alternating form on the threefold.}
Let $F$ be a general fiber of $S\to D_0$. It is smooth
and connected. Its quotient by $\tau$ is an elliptic
curve $F_0$. The map $F\to F_0$ has three totally ramified
points, where $F$ meets $T$, and no others. Hence $g(F)=4$
by Riemann--Hurwitz. Translating $u|_F$ gives $v:F\to B$.

The induced map $H_1(F,\mathbb Z)\to H_1(B,\mathbb Z)$
is onto. Indeed $T\to D_0$ is an unramified cover of
elliptic curves, providing a local section of $S\to D_0$
near each exceptional value. On the smooth part of the
fibration, the homotopy sequence identifies the quotient
of the fundamental group by the image of the fiber group
with the group of the punctured base. Inclusion of this
open surface into $S$ surjects on fundamental groups by
general position. The local sections kill the meridians
of the punctures in the quotient, so the quotient for
$S$ is exactly $\pi_1(D_0)$. Abelianizing gives exactness
at $H_1(S,\mathbb Z)$. Passing to the torsion-free quotient
identifies this group with $H_1(J,\mathbb Z)$, where the
kernel of projection to $D_0$ is $H_1(B,\mathbb Z)$.

Consequently $v^*H^1(B,\mathbb Z)$ is primitive of rank six
in $H^1(F,\mathbb Z)$. It is the orthogonal complement of
the pullback of $H^1(F_0,\mathbb Z)$ for the intersection
pairing, first rationally by the $\tau$-action and then
integrally by primitivity. The latter pullback is primitive
as well. Indeed a nonzero character of prime order of the
base curve killed by pullback would factor $F\to F_0$
through a connected unramified cover of that prime degree,
impossible for a ramified map of degree three. The pairing
on this rank-two sublattice is three times a unimodular
pairing. As the ambient lattice is unimodular, the
orthogonal complement has determinant nine also. To see
this, the quotient by the sum of the two primitive
orthogonal lattices identifies with the discriminant
group of each, by restricting integral functionals.
Thus the form
\[
       P(x,y)=\int_F v^*x\wedge v^*y
          \qquad (x,y\in H^1(B,\mathbb Z))
\]
has Pfaffian of absolute value three.

\paragraph{The cup rank.}
Write $w=u_*[S]$ and let $\eta$ be the degree-one point
class of $Y$. Use $j^*$ to identify rational cohomology
and decompose
\[
            j^*w=\alpha+\beta\eta+W,
\quad
 \alpha\in H^4(B),\quad \beta\in H^2(B),\quad
 W\in H^3(B)\otimes H^1(Y).
\]
The action preserves the rational summands, so all three
terms are $t$-invariant. Here and below we use $\mathbb Q$
coefficients until passing to an eigenbasis. If $U$ on $J$ corresponds
to $\eta$, then $u^*U=[F]/m$, since $Y\to D_0$ has degree
$m$. It follows by the projection formula that
$\int_B\alpha x y=P(x,y)$.
In particular $P$ is $t$-invariant, even though $F$ need
not be preserved by $t$.

We have $\beta\ne0$. Otherwise pushing $w$ onto $B$ by
a positive integral multiple of the rational projection
$J\to B$ gives zero, as is seen by pairing with $H^4(B)$.
The image of $S$ would then have dimension at most one,
since a surface image has positive degree against the
square of an ample class. The image of $F$ generates $B$
by the homology surjectivity, so the image must be a
curve whose normalization has genus at least three.
The nonconstant map from $F$ to that normalization must
be an isomorphism by Riemann--Hurwitz. But the map from
the smooth surface $S$ to the curve factors through its
normalization. This gives four independent holomorphic
one-forms restricting independently to $F$, whereas all
one-forms on $S$ come from $J$ and restrict through $B$,
of dimension three. This is a contradiction.

Work now over $\mathbb Q(\xi)$. Choose $t$-eigenvectors
$p_i,q_i$ with exponents $h_i,-h_i$, where
$(h_1,h_2,h_3,h_4)=(1,4,7,6)$. The first three pairs
belong to $B$, the last to $Y$. Normalize
$P(p_i,q_i)=1$ for $i\le3$ and $p_4q_4=\eta$,
writing products for wedges. Put $d_i=p_iq_i$,
$\omega=d_1+d_2+d_3$, and
$\Delta=(\int_B d_1d_2d_3)^{-1}$. Under a basis change
the Pfaffian and the evaluated volume both acquire the
same determinant. Hence $\Delta=\pm3$ by the computation
of $P$. By the eigenvalues and the chosen normalization,
\[
 \alpha=\Delta\omega^2/2,\qquad
 \beta=\sum_{i=1}^3 b_i d_i,\qquad
 W=c\,p_1p_2p_3p_4+c'\,q_1q_2q_3q_4 .
\]
All $b_i$ are nonzero by conjugacy and $\beta\ne0$.

We recall the rank argument to avoid assuming unit square
at this stage. In the pairing on second cohomology defined
by $j^*w$, the twelve vectors $p_iq_j$, $i\ne j$, give
six nonsingular pairs with their reversals. The part on
the four $d_i$ has rank at least three, since its leading
three by three minor is $2b_1b_2b_3$ in basis volume.
For each partition $ij|kl$ the remaining four vectors
$p_ip_j,q_kq_l,q_iq_j,p_kp_l$ have a pairing with
zero diagonal blocks and off-diagonal block of determinant
$\Delta b_r-cc'$, where $r$ is paired with $4$ in
the partition. Indeed the diagonal entries of this
two by two block are the negatives of the complementary
pair coefficients and the other two entries are $c,c'$
times the same permutation sign. Every such block has
rank at least one. The displayed three groups of vectors
are mutually orthogonal, as are distinct partitions.

Now $b_2(S)=22$ by $e(S)=8$ and $q(S)=4$.
The pairing factors through $H^2(S)$ up to a nonzero
factor, so even one invertible two by two block would
give rank at least $12+3+8=23$, which is impossible.
Thus $b_1=b_2=b_3=\lambda\ne0$ and $cc'=\Delta\lambda$.
The full determinant on the four $d_i$ is now
$-3(\Delta\lambda)^2$ in basis volume. The total rank
is $12+4+6=22$, proving the asserted surjectivity.

\paragraph{Normalization by the fixed curve.}
Use the rational isogeny identification to regard classes
on $B\times Y$ as classes on $J$, and write a subscript
$S$ for pullback by $u$. On $S$ we claim
\[
                 \omega_S=[T]+(2\lambda/\Delta)U_S .
\]
By surjectivity it suffices to pair with the pullbacks
of all degree-two classes. Against $U_S$ the left side
gives $\int_B\alpha\omega/m=3/m=n$, as does the right
side since $T\to Y$ has degree $n$. For
$\gamma\in H^2(B)$ the $T$ term vanishes and
\[
 \omega_S\cdot\gamma_S
   =\frac{\lambda}{m}\int_B\omega^2\gamma
   =\frac{2\lambda}{\Delta}\,U_S\cdot\gamma_S .
\]
Against the mixed summand both sides vanish, using
$\omega W=0$ and $u(T)\subseteq Y$. This proves the claim.

Intersecting with $T$ gives
$0=-2+2\lambda n/\Delta$, hence $\lambda=\Delta/n$.
Finally $\int_{B\times Y}W^2=2cc'/\Delta=2\lambda$.
Consequently
\[
 \deg(w^2)=\frac{1}{m}\left(2\int_B\alpha\beta
                  +\int_{B\times Y}W^2\right)
          =\frac{8\lambda}{m}=\frac{8\Delta}{mn}=\pm8.
\]
The negative sign is excluded by intersecting the effective
cycle $w$ with a general translate on $J$. This argument
uses geometric integration and hence fixes the sign
independently of a chosen lattice orientation.
\end{proof}

The local information about the map and the separation of points together yield the global embedding.

\begin{cor}[Albanese embedding]\label{surf28embedding}
The map $u$ is a closed immersion.
\end{cor}
\begin{proof}
Surjectivity in degree two is compatible with the Hodge
decompositions. All holomorphic two-forms on $S$ are thus
pullbacks of holomorphic two-forms on $J$. Since $K_S$
is base point free, the differential of $u$ has rank two
everywhere.

Consider $d:S\times S\to J$, $d(x,y)=u(x)-u(y)$.
Its topological degree is the self-intersection eight
by the diagonal formula. The diagonal of $S$ is open
and closed in $d^{-1}(0)$ by local injectivity. Its
local degree is
\[
          \int_S c_2(u^*TJ/TS)=K_S^2-\int_S c_2(TS)=8 .
\]
Indeed the normal bundle of the diagonal is $TS$, and
the normal differential into the trivial tangent bundle
of $J$ is the injective map $du$. Pulling back the Thom
class in a tubular neighborhood therefore gives the
Thom class of $TS$ times the Euler class of the quotient.

Choose a small neighborhood of the diagonal whose closure
meets no other point of $d^{-1}(0)$ and whose boundary
misses that fiber. Every sufficiently small regular value
has eight preimages in this neighborhood by invariance of
local degree and complex orientation. If another point of
$d^{-1}(0)$ existed, it could be approached outside that
closure by points where the differential of $d$ is invertible,
since the global degree is nonzero. The inverse function
theorem and density of regular values would then give
arbitrarily small regular values with at least one further
preimage, contradicting the global degree. Hence $u$ is
injective, and a proper injective holomorphic immersion is
an embedding. The algebraic conclusion follows by
analytification for projective varieties.
\end{proof}

\section{Integral cohomology and Hodge classes of the Albanese model}\label{hodge29}

Return to the complex surface $S$ of Section~\ref{main28sec}.
Write $u:S\hookrightarrow J$, $w=u_*[S]$ and retain $t,\tau,T,B,Y,j$
from Theorems~\ref{comp28} and~\ref{surf28exact}. Cohomology in
this section is Betti cohomology. The surjection in degree two
raises two separate questions. Does it hold on integral lattices?
Does a class of Hodge type admit a lift of the same type? The
answer to the first question is positive. For the second there
is already an index of three on divisors.

The preprint \cite{hodge29cm} states a general rational result for powers of CM abelian varieties. For the related case
of powers of Weil fourfolds of discriminant one see \cite{hodge29ff}.
Here we give a direct argument, including the coefficient rings
and supports of the classes. It uses the complex surface itself,
independently of the specialization argument.

\subsection{Integral comparison at the ramified prime}

We first identify the integral class to which the geometric cup
pairing must be compared. The square and the rational cup rank
alone would not justify replacing the class by a chosen witness.

\begin{lem}\label{hodge29model}
There is a $t$-equivariant isomorphism from $H^1(J,\mathbb Z_3)$
to the lattice $E$ of Section~\ref{glued27sec} carrying $w$ to
$w_*$ of Proposition~\ref{surf28rank} on fourth exterior powers.
\end{lem}
\begin{proof}
Set $X=H^1(B,\mathbb Z_3)$ and $Z=H^1(Y,\mathbb Z_3)$. By
Theorem~\ref{comp28}, $j^*H^1(J,\mathbb Z_3)$ has index three
in $X\oplus Z$. It projects onto each factor since each inclusion
of a subtorus induces a primitive inclusion on first homology.
The two factors are free of rank one over $\mathbb Z_3[\zeta_9]$
and $\mathbb Z_3[\zeta_3]$, respectively, by their rational
characters and the discrete valuation ring property.

Write $a^{[i]}=a^i/i!$ for a two-form. In the notation of
Theorem~\ref{surf28exact}, $m=3$, $n=1$, and
$\Delta=\lambda=3$. Thus, in the split coordinates, if
$\omega=-P^{-1}$ denotes the bivector inverse with the indicated
sign, then
\[
 j^*w=\alpha+\beta\eta+W,\qquad
 \alpha=3\omega^{[2]},\quad \beta=3\omega,\quad
 \operatorname{vol}_X=3\omega^{[3]},\quad
 W^2=6\operatorname{vol}_X\eta .
\]
Here $\operatorname{vol}_X$ integrates to one and
$\eta$ is the point class of $Y$.

Use the split model $X_*\oplus Z_*$ and the integral embedding
$f:E\to X_*\oplus Z_*$ of Lemma~\ref{geom28cover}.
It has index three and surjective projections by the formulas
for $f$ (the first component of $f(e_6)$ is a unit).
Decompose $(\bigwedge^4 f)w_*$ in the same way, with the ordered
volumes $\operatorname{vol}_{X_*}$ and $\eta_*$. For a direct
check set $P_*(x,y)$ equal to the coefficient of
$\operatorname{vol}_{X_*}$ in $\alpha_*xy$, and view $\beta_*$
as a skew matrix. Substituting the displayed $w_*$ gives
\[
 \det P_*=9,\quad \beta_*P_*=-3I,\quad
 \beta_*^2=6\alpha_*,\quad \beta_*^3=54\operatorname{vol}_{X_*},
 \quad W_*^2=6\operatorname{vol}_{X_*}\eta_*.
\]
Thus the same identities hold with stars, and $\beta_*$
is nonzero modulo three.

Any invariant alternating form on the first factor is of the form
$\operatorname{Tr}(a x\bar y)$ with $\bar a=-a$, using the trace
from $\mathbb Q_3(\zeta_9)$. Indeed invariance moves multiplication
by $t$ to multiplication by its inverse, and the trace pairing
represents the remaining linear functional. The two determinants
have valuation two, so the ratio of the two parameters is a unit
in the fixed field of conjugation. Its residue is $1$ or $-1$.
After extracting a square root of a unit congruent to $1$ by
Hensel's lemma, an equivariant integral identification therefore
gives $P=\epsilon P_*$ with $\epsilon=\pm1$. In this identification
$\alpha=\alpha_*$, $\beta=\epsilon\beta_*$ and
$\operatorname{vol}_X=\epsilon\operatorname{vol}_{X_*}$.

Identify the last factors equivariantly and write
$\eta=v\eta_*$ for a unit $v$. The fixed part in bidegree $(3,1)$
is a line over $\mathbb Q_3(\zeta_3)$ acting on the last factor.
Indeed its rational dimension is two by the eigenvectors of
Theorem~\ref{surf28exact}. Hence $W=(1\otimes\mu)W_*$ for some
$\mu$ in that field. Taking squares shows
$N(\mu)=\epsilon v$, so $\mu$ is a unit. The map $1\oplus\mu$
carries the entire split reference class to $j^*w$.

It remains to compare the sublattices of index three. Modulo
three each is a hyperplane given by a nonzero relation between
the two residue coordinates, since both projections are onto
and $t$ acts trivially on the index-three quotient. Two distinct
such hyperplanes intersect in the sum of the two residue kernels.
The intersection of their fourth exterior powers is the fourth
exterior power of their intersection, by a basis adapted to both.
Its component of bidegree $(2,2)$ vanishes since the second
residue kernel has dimension one. This contradicts the nonzero
reduction of $\beta\eta$. The hyperplanes agree, hence so do
their inverse images. Restrict the inverse comparison to these
lattices to obtain the assertion.
\end{proof}

We can now compare the integral cohomology of the embedded surface with that of its Albanese variety.

\begin{thm}[Integral Albanese surjectivity]\label{hodge29alb}
The integral cohomology of $S$ is torsion-free, and
$u^*:H^k(J,\mathbb Z)\to H^k(S,\mathbb Z)$ is onto in every
degree. The kernel in degree two has Hodge numbers $(1,4,1)$.
\end{thm}
\begin{proof}
First consider first homology. In the proof of
Theorem~\ref{surf28exact} the kernel of
$H_1(F,\mathbb Z)\to H_1(B,\mathbb Z)$ is the transfer of
$H_1(F_0,\mathbb Z)$, by Poincar\'e duality and the primitive
orthogonal complement calculation there. This transfer maps to
zero in $H_1(S,\mathbb Z)$, as follows.

Remove the eight isolated fixed points and their images, writing
$S^\circ$ and $V_0^\circ$ for the resulting spaces. There is a
transfer $H_1(V_0^\circ,\mathbb Z)\to H_1(S^\circ,\mathbb Z)$.
Use the ordinary covering transfer off the branch curve. It
descends because a meridian lifts in total to a meridian of the
ramification curve and these meridians generate the kernel on
filling the branch curve, by transversality. The kernel of
$H_1(V_0^\circ,\mathbb Z)\to H_1(V_0,\mathbb Z)$ is generated
by the images of the homology of the eight links, by excision.
Each link lifts to a three-sphere, so these images have zero
transfer. Now $H_1(F_0,\mathbb Z)$ maps to zero on $V_0$ by
Proposition~\ref{surf28fib}. Transfer on loops in $F_0$ avoiding
the branch points agrees with transfer on the ambient open
surfaces. This proves the vanishing.

Any torsion in $H_1(S,\mathbb Z)$ would come from the fiber by
the exactness over $D_0$ proved in Theorem~\ref{surf28exact}.
Its lift on the fiber would map to zero in $H_1(B,\mathbb Z)$,
and hence to zero on $S$ by the preceding argument. This proves
torsion-freeness, including cohomology by duality and the universal
coefficient theorem.

In degree one the assertion follows from the Albanese property.
In degree two consider the pairing $(x,y)\mapsto\int_J wxy$.
Its rank modulo three is $22$ by Lemma~\ref{hodge29model} and
Proposition~\ref{surf28rank}. At every other prime $\ell$, pass
to an unramified splitting extension of $\mathbb Z_\ell$.
The isogeny $j$ has unit degree, the eigenlines split integrally,
and $P$ is perfect. The normalizations in
Theorem~\ref{surf28exact} are therefore integral with unit
coefficients $\Delta=\lambda=3$, $cc'=9$. The blocks there
retain ranks $12,4,6$ after reduction, including at two.
The pairing factors through $H^2(S)$ of rank $22$, so pullback
is onto modulo every prime.

In degree three test by pairing with $H^1(S)$. At three, exterior
multiplication by $w$ on degree one is injective modulo three.
Otherwise $w$ would be divisible in the exterior algebra by a
nonzero vector and have zero square. At the other primes one
can pair $p_i$ with $q_i d_j$ and $q_i$ with $p_i d_j$ for
$j\ne i$ in the normalized eigenbasis. The pairings are units
and vanish on the remaining eigenvectors. In degree four the
pairing with $w$ is primitive by its unit square at three and
by the coefficients of $d_i d_j$ in split coordinates elsewhere.
This proves surjectivity integrally. Finally $h^{2,0}(J)=6$,
$h^{2,0}(S)=5$ and the kernel has rank six.
\end{proof}

\subsection{The Hodge lattice and algebraic generators}

The Hodge decomposition here is especially explicit. Let
$p_i,q_i$ have the exponents $h_i,-h_i$ of
Theorem~\ref{surf28exact} and use these labels on every factor
of a power. For a monomial put $r_i=\#p_i-\#q_i$. The difference
of its two Hodge indices is $r_1+r_2-r_3-r_4$ because the
holomorphic exponents are $1,2,3,4$. Multiplication of exponents
by $4$ cycles the first three labels and fixes the fourth,
and complex conjugation changes all signs. For a rational Hodge
class the full orbit of each monomial with nonzero coefficient
must have difference zero. The three equations and their negatives
are equivalent to
\[
                      r_1=r_2=r_3=r_4 .
\]
Conversely the span of such monomials over $\mathbb Q(\zeta_9)$
is Galois stable and of Hodge type $(k,k)$ in degree $2k$,
so it descends to the rational Hodge subspace.

Write $\operatorname{Hdg}^{2k}$ for integral classes of type
$(k,k)$. For one copy of $J$ the preceding test gives exactly
the $t$-invariants. In degree two they are spanned over the
splitting field by $d_i=p_iq_i$, in degree four by $d_id_j$
for $i<j$ and $p_1p_2p_3p_4,q_1q_2q_3q_4$, and in degree six
by the four triple products of the $d_i$. These are all the
fixed monomials by the exponent test modulo nine. Intersecting
with the integral lattices gives the equality integrally.

\begin{thm}[The fourfold and its embedded surface]\label{hodge29single}
Every integral Hodge class on $J$ is algebraic. The groups
$\operatorname{NS}(J)$ and $\operatorname{NS}(S)$ have rank four.
Moreover
\[
 \operatorname{NS}(S)=u^*\operatorname{NS}(J)+\mathbb Z[T],
 \qquad
 \operatorname{NS}(S)/u^*\operatorname{NS}(J)\simeq\mathbb Z/3,
 \qquad
 \det\operatorname{NS}(S)=-3^5 .
\]
\end{thm}
\begin{proof}
The isogeny $j$ allows the action which is the identity on $B$
and $t$ on $Y$ to descend to an automorphism $b$ of $J$.
Indeed $t$ acts trivially on $B\cap Y$, a cyclic group of order
three. In lattice coordinates $b^*$ is the operator of
Section~\ref{glued27sec}, characterized over the rationals
by these two actions.

At a prime other than three, use the integral splitting above.
The $d_i$ are in the span of divisors by Lefschetz $(1,1)$
and the Hodge test. Subtract the pair products from $w$ in
split coordinates. The two remaining monomials have coefficients
$c,c'$ with product $9$. They can be separated by $b^*$,
whose two eigenvalues are distinct cube roots of unity with
unit difference. This gives the assertion after the faithfully
flat splitting extension, hence over $\mathbb Z_\ell$.

At three put $K_i=(\bigwedge^i E)^t$ and let $D$ be the span
of products from $K_2$ in $K_4$. Write $g=1+t$ for addition
of endomorphisms on $J$. The following ranks are taken after
reduction in the ambient exterior lattices:
\[
\begin{aligned}
 \operatorname{rank}D&=5,\\
 \operatorname{rank}(D+\langle x,b^*x,g^*x\rangle)&=8
          && (x\in K_4,\ x^2\not\equiv0\bmod 3),\\
 \operatorname{rank}(K_2K_4)&=3,\qquad
 \operatorname{rank}(K_2K_4+\langle [Y]\rangle)=4 .
\end{aligned}
\]
For clarity, use the saturated fixed columns of
Section~\ref{glued27sec} in degrees $2,4,6$. Form the ten
unordered pair products of degree-two columns. These pair to
zero modulo three with $K_4$. Both operators preserve their
span, and on degree four the matrix for $g^*$ is
$\bigwedge^4(1+t^*|_{H^1})$. Adjoin successive rank-increasing
columns from $K_4$ to the products. The three added columns
give $27$ combinations modulo three, of which $18$ have
nonzero square. Adjoining each such combination and its two
images to the products gives rank eight in all $18$ cases.
For $[Y]$ take the volume of the primitive first cohomology of
$J/Y$, the first six coordinates of $E$, up to a unit.
These computations and the following minors are reproduced by
\texttt{hodge29.py}.

Apply the calculation to $x=w$. All the columns now used are
algebraic by Lefschetz $(1,1)$, pullback, intersection and the
curve $Y$. The fixed lattices are saturated, so reduction and
Nakayama's lemma prove generation at three. The local calculations
prove the integral assertion since the cokernel is finitely
generated. A point gives the top class.

On the surface, $u^*$ is onto rational Hodge classes by
semisimplicity of polarizable rational Hodge structures and
Theorem~\ref{hodge29alb}. Its restriction to the four divisor
directions is injective by the nonsingular block on the $d_i$.
By the same theorem $u_*:H^2(S,\mathbb Z)\to H^6(J,\mathbb Z)$
is a primitive injection, dual to pullback in degree two.
Thus it identifies $\operatorname{NS}(S)$ with
$\operatorname{Hdg}^{6}(J)$ by equality of ranks and saturation.
Under this identification the pullback of a divisor $x$ maps
to $xw$, and $[T]$ maps to $[Y]$.

Away from three the block on the $d_i$ has unit determinant.
At three substitute $w_*$ by Lemma~\ref{hodge29model}.
For the four saturated columns $x_i$ of $K_2$, the columns
$x_i w_*$ have rank three modulo three and a maximal minor
$-12$ in the exterior basis. Adjoining the first-six-coordinate
volume gives rank four. The Gram matrix with entries
$x_ix_jw_*$ in ordered volume has determinant $-3^7$.
Consequently the index is three, with quotient generated by
$[T]$. The determinant on the full surface lattice of divisors
has valuation five at three and zero elsewhere. Its sign follows
from the Hodge index theorem.
\end{proof}

\subsection{Products and geometric coniveau}

The coefficient at three in the preceding index explains why
an integral surjection on cohomology by itself cannot transport
all integral Hodge classes. Away from three one can instead
lift by characters, including in odd degrees on individual
factors.

\begin{thm}[Mixed products and supports]\label{hodge29powers}
Let $X=J^a\times S^b$ with $a,b\ge0$ and let $R=\mathbb Z[1/3]$.
Every Hodge class with coefficients in $R$ on $X$ is algebraic
with coefficients in $R$. More generally, let $V\subset H^d(X,\mathbb Q)$
be a rational Hodge substructure with all Hodge indices at least
$c\ge0$. There is a closed algebraic subset of $X$ of codimension
at least $c$ off which every class of $V\cap H^d(X,R)$ vanishes.
\end{thm}
\begin{proof}
Work first on powers of $J$ over the splitting ring
$R'=R[\zeta_9]$. The $t$-eigenlines split integrally since nine
is invertible. One can work locally at each prime of $R'$ to
choose the normalized bases above. Any monomial satisfying the
Hodge test factors, up to sign, into pairs $p_iq_i$ and blocks
$p_1p_2p_3p_4$ or $q_1q_2q_3q_4$, with arbitrary factor positions.
The pairs on different factors are also spanned by divisors
by the same test and Lefschetz $(1,1)$. For a block first use
the single-copy construction in Theorem~\ref{hodge29single}.
Pull back by addition from four copies of $J$ and apply the
alternating sum of the maps setting subsets of the four inputs
to zero, with sign $(-1)^{\#\text{inputs set to zero}}$.
This retains exactly degree one on each copy. Apply the character
projectors for $t$ separately on these four copies to select
one ordering of the four distinct eigenvalues. The coefficient
is a sign, with no factorial. The projectors are combinations
of graphs with coefficients in $R'$. Pull back by the appropriate
coordinate projections and diagonals to obtain any placement.
This proves algebraicity by faithful flatness.

For the passage to $S$ grade each source by
\[
                 \Gamma=\mathbb Z^4/\mathbb Z(1,1,1,1),
 \qquad  \deg_\Gamma(p_i)=e_i,\quad \deg_\Gamma(q_i)=-e_i.
\]
In any fixed cohomological degree, equality of these characters
is equivalent to equality of all six conjugate Hodge differences.
Every rational Hodge substructure splits by these characters
over $\mathbb Q(\zeta_9)$. Indeed it is stable under projection
to the Hodge summands and, by rationality, under all conjugates
of these projections. The projectors are diagonal in the same
monomial basis. In particular the kernel of pullback to $S$
is graded. Its integral version over $R'$ is graded as well,
being saturated with the source projections integral. By
Theorem~\ref{hodge29alb} this gives the quotient grading on
$H^*(S,R')$. The K\"unneth formula now gives a graded surjection
from the cohomology of $J^{a+b}$ onto that of $X$. Rational
Hodge classes after splitting are precisely the degree-zero
character part. Every integral element there lifts in the same
character, proving the first assertion after descent.

For the support assertion take a character represented by
$r=(r_i)$ occurring in $V$. The largest absolute Hodge difference
among its conjugates is
\[
 L=\max_{\#I=2}\left|\sum_{i\in I}r_i-\sum_{i\notin I}r_i\right|
   =\min_{m\in\mathbb Z}\sum_i|r_i-m|.
\]
Indeed order the four integers and choose $m$ between the two
middle ones. Since $V$ is rational, $L\le d-2c$ and $L\equiv d$
modulo two. Realize this character by a monomial of degree $L$
on $A=J^L$, using one letter per factor with the signs of
$r_i-m$. For $L=0$ use a point. Locally over the splitting ring
take its Poincar\'e dual basis monomial $z$ of opposite character
in degree $2\dim A-L$. For each vector $y$ of the chosen
character in the split lattice of $V$, the tensor $z\otimes y$
on $A\times X$ has character zero. By the first assertion it
is a cycle class of codimension $\dim A+(d-L)/2$ with the
same local coefficients. Acting on the chosen monomial gives
$y$. The projection of the cycle's support to $X$ has codimension
at least $(d-L)/2\ge c$.

Finally the subgroup of classes supported in codimension at least
$c$ is the sum of the kernels of restriction off such closed sets.
It commutes with the flat extensions just used, by exactness
and the finite triangulability of complex algebraic varieties.
Faithful flatness gives the desired inclusion over $R$.
Taking a finite union for generators of the lattice gives one
closed set.
\end{proof}

In particular the full rational coniveau statement here follows
without transferring any cycle from positive characteristic.
The mixed-product argument controls the integral defect away
from three. It leaves the three-primary question on general
products open. The single-copy result uses the extra curve and
the two endomorphisms precisely at that prime.

\begin{cor}[Primes needed for a cohomological section]\label{hodge29section}
There is a correspondence in $\mathrm{CH}^2(S\times J)\otimes
\mathbb Z[1/3]$ whose action is a right inverse to $u^*$ in
every degree. There is no right inverse even on degree two
preserving Hodge structures over $\mathbb Z_{(3)}$.
\end{cor}
\begin{proof}
The equation for a right inverse is linear in the degree-four
Hodge lattice of $S\times J$, by K\"unneth and Poincar\'e duality.
After the flat splitting extension and localization at each prime,
the character surjections in the preceding proof admit sections
on every free summand. These preserve the characters, so their
graphs as cohomological operators correspond to degree-four
tensors of character zero. Solvability descends by faithful
flatness applied to the cokernel of the linear map. Theorem
\ref{hodge29powers} makes the resulting tensor algebraic over
$\mathbb Z[1/3]$. A section at three would lift $[T]$ to a
divisor class at three, contrary to Theorem~\ref{hodge29single}.
The asserted splitting is on cohomology. No identity modulo
rational equivalence is required.
\end{proof}

\section{The exact integer for an algebraic section}\label{sec:denom30}

A cohomological splitting with three inverted need not give the
smallest integral multiplier. We determine this multiplier by
correcting a correspondence coming from addition on $J$. A cycle
on $S\times J$ acts from left to right by cup product and
integration along $S$.

\begin{thm}[The section ideal]\label{denom30}
Let $I(u)$ be the set of integers $m$ for which some
$Z\in\mathrm{CH}^2(S\times J)$ satisfies
$u^*Z_*=m\,\mathrm{id}$ on all of $H^*(S,\mathbb Z)$. Then
\[
                              I(u)=3\mathbb Z .
\]
The ideal is unchanged if one allows arbitrary integral morphisms
of Hodge structures as sections up to a multiplier.
\end{thm}
\begin{proof}
The index in Theorem~\ref{hodge29single} forces every such $m$
to be a multiple of three, even for a Hodge section. By
Corollary~\ref{hodge29section} some power of three is in $I(u)$.
We need only construct a multiplier of valuation one at three.

Let $m_J$ be addition and let $C=(u\times 1)^*m_J^*[u(S)]$.
Its components are given by the exterior coproduct of $w$
followed by pullback in the first factor. Work over
$\mathbb Z_3$ with the basis of Lemma~\ref{hodge29model}. Write
$e_A$ for an increasing wedge indexed by a subset of
$\{0,\ldots,7\}$. The orientation is fixed by the square eight.
For $|A|=i$, $|B|=4-i$ put
\[
 Q_i(A,B)=\int_J e_A e_B w,\qquad
 C_i(A,B)=\mathrm{sgn}(A,B)\,(w_*)_{A\cup B}.
\]
The sign is that of sorting the concatenation, and the
entry is zero for a repeated index. Thus $C_i$ records the
coproduct before restriction. In degrees zero and four the
action of $u^*C_*$ is multiplication by eight. In degree one
the identity $C_1Q_1^t=4I_8$ gives multiplication by $-4$
with our convention. Indeed, for the basis covector dual to
$e_i$ let $\iota_i$ denote exterior contraction. Then
$2(\iota_i w)w=\iota_i(w^2)$, and wedging on the left by
$e_j$ and integrating gives $4\delta_{ij}$ for the pairing
of $e_j$ with $(\iota_i w)w$. The $(3,1)$ term of the
coproduct is $-\sum_i(\iota_i w)\otimes e_i$, giving the
minus sign. The correspondence on $S\times S$ obtained after
restriction is symmetric under exchange of the two factors,
since addition commutes with exchange. Its degree-three
action is therefore dual to the degree-one action and is
again multiplication by $-4$.

For degree two put $Q=Q_2$, $B=C_2$ and number pairs in
lexicographic order from zero. Use the principal index set
$P=\{0,\ldots,19,22,27\}$. Write $N_P$ for the restriction of
a square matrix to these rows and columns. Then
$\det Q_P=-1$. The corresponding pullbacks form a basis of
$H^2(S,\mathbb Z_3)$ by the rank and the unit Gram determinant.
The matrix of pairings of inputs with outputs of $u^*C_*$
on this basis is $(QBQ)_P$.

The class $u_*[T]$ is a unit multiple of $e_0\cdots e_5$ by
Theorem~\ref{hodge29single}. Multiply $[T]$ by the inverse
unit and denote the resulting class by $\tau_0$. Its column
of pairings with the pullbacks is $y$, zero except for a one
at the pair $67$. Take the divisor vector $x$ with coordinates
\[
\begin{split}
(&-1,-1,1,1,-2,1,2,3,0,0,3,-2,-4,0,\\
 &0,0,4,2,0,0,-1,1,0,-1,-2,2,1,3)^t .
\end{split}
\]
Indeed $(\bigwedge^2 t^*)x=x$, so the degree-two Hodge test
and Lefschetz's theorem supply this divisor over $\mathbb Z_3$.
The exact calculation is
\[
 \det (QBQ)_P=-36864,\qquad
 \det (QBQ+yx^tQ)_P=24576=3\cdot 2^{13}.
\]
In column $B'$ of $Q$ insert the coefficient of the complementary
four-set in $w_*$ with the sign of $(A,B',(A\cup B')^c)$
when $A\cap B'$ is empty. Use zero otherwise. Form $B$ by
the coproduct rule. Restrict after multiplication and eliminate
with exact integers. The program \path{section30.py} repeats
these three minors. The last one is the pairing determinant for
$C+\tau_0\times x$. The correction acts only in degree two.

Replace the divisors in the correction by integral lifts of
their residues modulo nine in the N\'eron--Severi groups.
This preserves the valuation of the determinant. We now have
an integral correspondence $C'$ for which $F=u^* C'_*$ on
total cohomology has determinant of valuation one. Its adjugate
is an integral polynomial in $F$ by Cayley--Hamilton. It is
therefore realized by a correspondence on $S$ using the diagonal
and compositions. Composing it with $C'$ gives the multiplier
$\det F$. B\'ezout's identity with the power of three already
obtained gives the multiplier three over $\mathbb Z$.
\end{proof}

The loss occurs only in middle cohomology. We can therefore
avoid paying for every factor in low and high degrees.

\begin{cor}[Degree-dependent transfer]\label{denomprod30}
For $b\ge1$ and $0\le k\le4b$ put
\[
 d_b(k)=\min\{b,\lfloor k/2\rfloor,\lfloor(4b-k)/2\rfloor\}.
\]
There is an integral algebraic correspondence from $S^b$ to
$J^b$ whose composition with $(u^b)^*$ in degree $k$ is
$3^{d_b(k)}$ times the identity. For a smooth projective
complex variety $X$, if the integral Hodge conjecture holds in
codimension $r$ on $X\times J^b$, the integral Hodge defect in
that codimension on $X\times S^b$ is killed by
$3^{\min(b,r,\dim X+2b-r)}$.
\end{cor}
\begin{proof}
Work first over $\mathbb Z_{(3)}$. On $S$ the projectors to
degrees zero and four are given by a point. For the odd part
apply $(1-[-1]^*)/2$ to the output of $C$ on $J$. The
endomorphism obtained after restriction is zero on the even
part and invertible on the odd part by the preceding proof.
Its inverse on the odd part is a polynomial in the endomorphism
there, by its characteristic polynomial. Precompose by this
polynomial before mapping to $J$. This lifts the odd projector.
The two point projectors lift using $C/8$ after the respective
projector. Subtract the three projectors on $S$ from the
identity to obtain the middle projector. It lifts with multiplier
three by Theorem~\ref{denom30}.

Expand the external product of identities into the middle and
complementary projectors. A term with $j$ middle factors has
degree at least $2j$ and at most $4b-2j$, and lifts with
multiplier $3^j$. Retain just the terms with $j\le d_b(k)$
and equalize the multipliers. For the mixed product tensor with
the identity of $X$. The same count in degree $2r$ gives
$j\le\min(b,r,\dim X+2b-r)$. There are no K\"unneth torsion
terms involving $S^b$ since its cohomology is free. Away from
three take the external product of the section of
Corollary~\ref{hodge29section}. Clearing denominators in both
constructions and taking a B\'ezout combination gives the stated
integral multiplier. The lifted Hodge class on the ambient
product is algebraic under the given hypothesis. Pull its cycle
back to obtain the multiple downstairs.
\end{proof}
These are identities of actions on cohomology. Sharpness for
one surface in degree two follows from the divisor obstruction.
We do not know sharpness for arbitrary powers.

\section{A curve criterion for the square}\label{hsquare30}
The ramified prime on $J^2$ admits a test by a single intersection
number. Write $A=J^2$. Call a divisor class $D$ on $A$ a cross
class if its restrictions to the two axes vanish. Its tensor in
$H^1(J)\otimes H^1(J)$ is called perfect at three if the associated
matrix has determinant prime to three.

\begin{thm}\label{hcurve30}
There exists an integral cross divisor class $D$ perfect at three.
For any such choice the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Some irreducible curve $C\subset A$ satisfies
$D\cdot C\not\equiv0\pmod 3$.
\item Integral Hodge classes of one-cycles are algebraic on every
power of $J$.
\item All integral Hodge classes on $A$ are algebraic.
\end{enumerate}
Without any curve hypothesis the cokernel of the integral cycle
class map into the Hodge lattice of $A$ is killed by the indicated
integer:
\[
\begin{array}{c|rrrrrrrrr}
\text{codimension}&0&1&2&3&4&5&6&7&8\\ \hline
\text{annihilator}&1&1&3&3&9&27&9&3&1 .
\end{array}
\]
In codimensions two and seven the cokernel is cyclic of order
dividing three.
\end{thm}

\subsection{The residue for curves}
We work over $R=\mathbb Z_3$. By Theorem~\ref{hodge29powers}
this suffices for all assertions about cokernels. Put
$E=H^1(J,R)$ and use the model of Lemma~\ref{hodge29model}.
The cross divisor lattice is $(E\otimes E)^t$ and the cross part
of the one-cycle Hodge lattice in homology is
$(E^\vee\otimes E^\vee)^t$. Indeed opposite exponents are
the only pairs with sum zero modulo nine, and these pairs are
exactly the ones passing the Hodge test. The same argument with
differences gives the Hodge endomorphism lattice
$\operatorname{End}_t(E)$, where throughout we extend integral
Hodge lattices to $R$.

The last ring identifies with
\[
 \mathcal O=\{(a,b')\in R[\zeta_9]\oplus R[\zeta_3]:
             a\equiv b'\text{ in the common residue field}\}.
\]
In fact the two rational summands have distinct simple characters
over $\mathbb Q_3$, so commuting endomorphisms act by multiplication
on them. In the split chart of Lemma~\ref{hodge29model}, the
projections of the lattice are onto and the lattice is given by a
single relation with both residue coefficients nonzero. Preserving
it gives precisely this ring. In particular $E$ is free of rank
one over $\mathcal O$ after rescaling one coordinate by a unit.
The involution $a\mapsto\bar a$ inverts both roots of unity.
The ring is generated over $R$ by $t,b$ of
Theorem~\ref{hodge29single}. Indeed $tb^{-1}$ and $b$ act as
$(\zeta_9,1)$ and $(1,\zeta_3)$, respectively, and their
differences from one generate the two separate uniformizer ideals
by taking polynomials without constant term in those differences.

The calculation below finds a perfect tensor in $(E\otimes E)^t$.
It gives an integral cross divisor as asserted, by lifting its
residue in the integral cross lattice and applying Lefschetz
$(1,1)$. Fix such a $D$. Inverting its matrix gives a perfect
invariant bilinear form $F$ on $E$. Relative to $F$, all invariant
forms are obtained by applying $\mathcal O$ in one argument. The
adjoint on this ring is conjugation, since the adjoint of $t$
is $t^{-1}$ and $t$ generates the rational algebra. We may choose
a symmetric perfect invariant form $G$. Indeed $F^{\rm tr}$
differs from $F$ by a unit in one argument. Transposing twice
shows that the unit has residue $1$ or $-1$. In the second case
$(F-F^{\rm tr})/2$ would be perfect alternating, impossible since
the Jordan blocks of $t$ modulo three have sizes seven and one,
as seen from the basis used below. Indeed the last vector of the long chain pairs to zero with
$(t-1)E$ and the fixed short chain, and moving $(t-1)^6$ across
the pairing makes its value on the first vector equal to the
reversed value. In the first case take $G=(F+F^{\rm tr})/2$.

Identify cross curve tensors with $a\in\mathcal O$ by the form
$G(ax,y)$. The intersection with $D$ is the trace on $E$ of
multiplication by a fixed unit times $a$ or $\bar a$, by matrix
contraction. Modulo three this trace is eight times the residue
of the multiplier, since the maximal ideal $\mathfrak m$ acts
nilpotently on $E/3E$. Thus its kernel modulo three is exactly
$\mathfrak m$.

In fact $\mathfrak m$ is precisely the cross submodule supplied
by pushing one-cycles on $J$ to $A$ under pairs of endomorphisms.
On one copy the alternating forms correspond to
$\bar a=-a$. All are algebraic by Theorem~\ref{hodge29single}.
The diagonal gives these same forms in the cross component, and
the two axis terms can be subtracted. Acting on one factor gives
the ideal generated by the alternating parameters. They all have
zero residue, and the two parameters
\[
 (\zeta_9-\zeta_9^{-1},0),\qquad
 (0,\zeta_3-\zeta_3^{-1})
\]
generate $\mathfrak m$. Conversely both endomorphisms of any
pair act through $\mathcal O$, proving the equality. Consequently
the quotient by these curve classes and the axes is exactly
$\mathbb F_3$. One curve as in (i) fills it, and if all Hodge
curve classes are algebraic then some irreducible component must
have nonzero residue. On higher powers $H_2$ is the direct sum
of the individual $H_2$ and the pairwise cross terms, all realized
by coordinate inclusions. This proves the criterion for curves
and the assertion in codimension seven.

\subsection{An exterior calculation through the middle degree}
Write $L_d$ for the degree-$d$ Hodge lattice on $A$ extended to
$R$, $K_d$ for its analogue on $J$, and $m:A\to J$ for addition.
In degrees $0,2,4,6,8$ the ranks of $L_d$ are
$1,16,132,432,648$, by counting subsets of the sixteen letters
satisfying the character test. For $d=4$ let $U$ be generated
by $L_2L_2$, the two copies of $K_4$ and $m^*K_4$, closed under
interchange and pullbacks on the first factor by
\[
              t,\quad b,\quad 1+t,\quad t-1,\quad [-1],\quad [2].
\]
Let $U'$ also allow the individual bidegree components of $m^*K_4$
before taking the same closure. For a two-form $x$ put
$x^{[j]}=x^j/j!$ in the exterior lattice. This is integral by
expansion in distinct two-letter terms.

Here are cumulative ranks modulo three, always in the ambient
exterior lattice. In the last two rows $x$ runs over the eight
cross basis elements specified by the elimination below.
\[
\begin{array}{c|l|r}
 d&\text{successive inputs within the row}&\text{ranks}\\ \hline
 4& L_2L_2,\quad U,\quad U'&95,131,132\\
 6& L_2L_4,\quad x^{[3]},\quad K_6\text{ on the axes}
       &428,430,432\\
 8& L_2L_6,\quad x^{[4]},\quad
     \text{components of }m^*K_8,\quad L_4L_4
       &637,637,646,648
\end{array}
\]
Here a class on an axis in the cohomology calculation denotes
pullback by the corresponding projection.

For reproducibility, take the saturated fixed columns of the
exterior powers of $t$ on $E$ for $K_d$, and in degree two on
$E\oplus E$ for $L_2$. Separate the latter columns by bidegree
and retain independent columns in order. Among the eight mixed
columns one has matrix rank eight modulo three. For the addition
map replace letter $i$ by the sum of letters $i$ and $8+i$,
numbered from zero. For each closure, append independent images
of all retained columns until the list stops growing. The maps
$[2]$ and $[-1]$ coincide in this reduction. To compute a
divided power of a cross tensor select terms with strictly
increasing first indices and wedge them, with the original
coefficients. This counts each nonzero unordered selection once.
The full elimination is in \texttt{hodge30.py}. It uses the
basis $e_6,(t-1)e_6,\ldots,(t-1)^6e_6,(t-1)e_6-e_0$ modulo three
in the lattice notation, with an invertible change of coordinates
checked in the calculation. All final ranks equal the rational
ranks, so saturation of Hodge lattices and Nakayama's lemma give
generation over $R$.

In particular $U'=L_4$ and $[L_4:U]=3$. To see the latter
index, the two extreme components are already available. Parity
on the first factor then separates the middle component from the
two odd ones. On the odd components $[2]^*$ has eigenvalues
$2,8$, with difference of valuation one. Thus $3U'\subset U$,
and the rank $131$ gives the index. This proves the
codimension-two assertion since all of $U$ is algebraic.

\subsection{Divided powers and the passage to homology}
For a one-cycle class $z$ on any abelian variety the divided
exterior powers $z^{[j]}$ in homology are algebraic. Indeed
Pontryagin multiplication in homology is exterior multiplication
on $H_1$, by the product description of a real torus. For an
irreducible curve use the addition map on the $j$-th symmetric
power of its normalization. The quotient from the ordered
product has degree $j!$, giving the claimed class since homology
is torsion-free. The expansion of divided powers of a sum gives
the general assertion, including $R$-linear combinations.

Assume (i). The tensor inverse to $D$ in the cross homology
lattice is algebraic by the curve criterion. Under Poincar\'e
duality its $(8-j)$-th divided power gives $D^{[j]}$ up to a
unit, with the inverse oriented so its two bases are dual to
those for $D$. In fact choose bases $p_i,q_i$ of the two copies
of $E$ with $D=\sum_{i=1}^8p_iq_i$. Complementing the matching
pairs in the dual bases gives the formula, up to the unit
relating their ordered volume to the fundamental orientation.
Every other cross divisor is obtained from $D$ by acting on
one factor by an element of $\mathcal O$. Divided powers commute
with these pullbacks, first for actual endomorphisms and then
by $3$-adic continuity. The algebraic span is closed since it is
a submodule of a finite free $R$-module. Thus all cross divided
powers are algebraic.

As a correspondence $D^{[j]}$ acts only from degree $8-j$ to
degree $j$ and is an isomorphism there, with the appropriate
Hodge shift, by the same complementary basis formula. It follows
that the individual cohomological degree projectors are algebraic.
Indeed compose with $D^{[8-j]}$ to obtain an automorphism on
the desired degree and zero elsewhere. Its characteristic
polynomial on that degree has unit constant coefficient, so the
identity there is a polynomial in positive powers of this
composition. Hence all bidegree projections on the square are
available. The rank table now proves algebraicity through degree
eight. Applying the two degree-reversing correspondences on
each bidegree gives all higher degrees. This proves (i) implies
(iii). The reverse implication follows from the curve criterion.

For the unconditional bounds, the degree-six row gives
$3L_6$ since $3x^{[3]}$ is algebraic and $3L_4$ is algebraic.
In degree eight the products require at most a factor nine. The
same bound suffices for projections of $m^*K_8$. Remove the
extremes and split by parity as above. For the odd terms evaluate
the first-factor pullback by $[a]$ at $a=1,2,3,4$, obtaining
$a$ times a cubic polynomial in $a^2$. For the remaining even
terms take $a=1,2,3$, obtaining $a^2$ times a quadratic.
In Lagrange interpolation the respective denominators
$a^\epsilon\prod_{b\ne a}(a^2-b^2)$ over the indicated ranges
have valuations at most two for $\epsilon=1,2$, respectively.
This proves the middle bound.

Finally run the rows for degrees four and six in homology.
A perfect invariant form identifies $E$ with $E^\vee$,
transporting the Hodge lattices with the degree shifts since
it pairs opposite characters. Pullbacks in the calculation
become pushforwards by the adjoint endomorphisms, which exist
since conjugation preserves the displayed order and the generators
are given by actual endomorphisms. The addition substitution
becomes diagonal pushforward, and products are Pontryagin
products. All single-factor inputs remain algebraic. In degree
two in homology a factor three suffices by the curve computation.
Thus in degree four the products cost a factor nine and the
projected diagonal classes at most three by the same separation
of odd components. These are separate inputs to $U'$, so a
factor nine suffices for the whole row. In degree six the
products require at most $3\cdot9$, and $27x^{[3]}=(3x)^{[3]}$
is algebraic by the symmetric-power construction. These are the
claimed bounds in codimensions six and five. This finishes the
proof of Theorem~\ref{hcurve30}.\hfill$\square$

The indices computed above concern specified subgroups of cycle
classes. They do not give a nonalgebraic Hodge class. In
particular the existence of a curve passing the residue test
remains open here.

\subsection{A single Jacobian and a genus bound}
The integral product criterion of Voisin
\cite[Proposition 2.1 and Corollary 2.5]{Voisin31} is the
precedent for this argument. One can also express the curve condition without first
choosing a divisor. This uses the theorem on products of
Jacobians of Beckmann and de Gaay Fortman
\cite[Theorem 1.2]{BDG30} in one direction.

\begin{cor}[A prime-to-three Jacobian retract]\label{jac30}
The conditions of Theorem~\ref{hcurve30} are equivalent to
the existence of a smooth connected projective complex curve
$C$ and homomorphisms
\[
        J\xrightarrow{i}\operatorname{Jac}(C)
          \xrightarrow{p}J,\qquad pi=[m],\quad 3\nmid m .
\]
Moreover the normalization of every curve passing the
intersection test admits such a retraction for $J^2$ itself.
Its genus is at least eight.
\end{cor}
\begin{proof}
Given a witnessing curve, take its normalization $C$ and the
map $f:\operatorname{Jac}(C)\to J^2$ induced by the two
projections. On $H^1(J^2,\mathbb Z_3)$ consider the pullback
under $f^*$ of the principal alternating form. By the Abel
map it is exactly integration of two pulled-back classes on
$C$. Use the symmetric unit form $G$ on each summand as in
the curve calculation. The resulting two by two matrix over
$\mathcal O$ is skew-adjoint for conjugate transpose. Its
diagonal entries are in $\mathfrak m$ and the upper-right
entry is a unit by the intersection test. Its reduction
modulo $\mathfrak m$ is therefore invertible. The form is
perfect at three. Equivalently the homomorphism
$f\lambda_C^{-1} f^\vee:(J^2)^\vee\to J^2$, with
$\lambda_C$ the principal polarization, has degree prime to
three. Composing its inverse up to a prime-to-three multiplier
with $\lambda_C^{-1}f^\vee$ gives the required section up to
that multiplier. Surjectivity of $f$ proves the genus bound.
Restriction to one factor gives the displayed assertion.

Conversely, on every power take the products of $i$ and $p$.
Push a Hodge class in homological degree two into the product
of Jacobians. It is algebraic there by the cited theorem.
The return map recovers $m^2$ times the class, since
multiplication by $m$ acts by $m^2$ on second homology.
This handles three, and Theorem~\ref{hodge29powers} handles
the other primes. Theorem~\ref{hcurve30} completes the proof.
\end{proof}
\section{Adding a surface without a common Hodge factor}\label{mixedH30}

The preceding integral results extend to products with a
geometrically different surface. The issue in integral
coefficients is that an orthogonal projection to the
N\'eron--Severi space can have denominators. We avoid this
projection. For related rational reductions by complementary
factors see \cite{RM30,mixed30}. Integral determinant tensors
for repeated K3 factors are studied in \cite{det30}.

\begin{thm}[A K3 factor with integral coefficients]\label{K3H30}
Let $Y=J^a\times S^b$ with $a,b\ge0$ and let $X$ be a
complex projective K3 surface whose transcendental rational
Hodge structure is not of CM type. This includes every $X$
of odd Picard number. Write $L^r(Z)$ for the integral lattice
of Hodge classes in degree $2r$, zero outside the dimension
range. Then
\[
 L^r(Y\times X)=
 L^r(Y)\ \oplus\
 \big(L^{r-1}(Y)\otimes\mathrm{NS}(X)\big)\
 \oplus\ L^{r-2}(Y)[\mathrm{pt}].
\]
The integral Hodge conjecture in all degrees on $Y\times X$
is equivalent to that on $Y$. In particular it holds
unconditionally for $J\times X$ and $S\times X$, and for every
such $Y\times X$ after inverting three. For $J^2\times X$ it
is equivalent to the curve condition of Theorem~\ref{hcurve30}.
\end{thm}

\begin{proof}
The first cohomology of $J$ splits into lines over
$\mathbb Q(\zeta_9)$ as in Section~\ref{hodge29}. Thus its Hodge
group lies in the torus centralizing the order-nine action.
Exterior powers, products, duals, twists and quotients are
therefore of CM type. Theorem~\ref{hodge29alb} gives this
property for the entire cohomology of $Y$.

The orthogonal complement $T_X$ of $\mathrm{NS}(X)_\mathbb Q$
in $H^2(X,\mathbb Q)$ is simple. Indeed a decomposition into
polarizable rational Hodge summands puts the unique $(2,0)$
line in one summand. Every other summand has type $(1,1)$,
which is impossible by the Lefschetz theorem and nondegeneracy
on the divisor space. If $T_X$ were of CM type, its characters
for the Hodge group would occur in conjugate inverse pairs.
The real Hodge group in this torus case is compact, since it
preserves the positive Hodge metric and commutes with the
Weil operator. There is no trivial character, as a fixed
subspace would give rational $(1,1)$ classes. Connectedness
therefore makes the dimension even. This proves the odd
Picard assertion since $b_2(X)=22$.

A mixed rational Hodge tensor involving $T_X$ would give a
nonzero map from its dual to a twist of cohomology of $Y$.
Simplicity would make this an injection into a CM object,
contrary to the hypothesis. Hence the displayed decomposition
holds rationally. Integrally, each Hodge lattice is saturated
in a free group, as is $\mathrm{NS}(X)$ by Lefschetz $(1,1)$.
Tensor products of such inclusions are saturated by extending
bases, and K\"unneth is integral here. Intersection with the
integral lattice proves the formula without dividing by the
discriminant. External products give sufficiency, and pullback
at a point gives necessity. Use the divisor theorem and a point
for the classes on $S$.
\end{proof}

More generally, for any smooth projective $X$ with torsion-free
cohomology the same argument gives the integral external product
formula in every degree if the only common simple factors of
the appropriately twisted dual cohomology and that of $Y$ are
Tate. This hypothesis is needed in the argument. For instance
a repeated K3 factor has a diagonal with a nonzero transcendental
component. The theorem gives no integral separation of that
diagonal into exterior products of divisors.

\section{A divided cube and the defects on all mixed products}\label{mix31sec}

Two questions can be treated uniformly. How early in codimension
can the curve test be detected? How many independent obstructions
can appear as we add factors? We first record the coefficient
argument that gives a test in codimension three.

\subsection{A prime-local divided-power test}
For an abelian variety $B$ of positive dimension $g$ write
$D$ for a cross divisor on $B^2$, as in Section~\ref{hsquare30}.
For a prime $\ell$ call $D$ perfect at $\ell$ if its cross
matrix is invertible over $\mathbb Z_{(\ell)}$. The degree
of $D^{[2g]}$ on $B^2$ is then a unit at $\ell$ by the
determinant expansion. We say a class is algebraic
at $\ell$ when a multiple prime to $\ell$ is algebraic.

\begin{prop}[Prime-power tests]\label{digitsh31}
Suppose $B$ is complex, $\ell$ is odd and $D$ is perfect at $\ell$. The
following assertions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every integral Hodge class of curves on every power of
$B$ is algebraic at $\ell$.
\item $D^{[2g-1]}$ is algebraic at $\ell$.
\item $D^{[\ell^a]}$ is algebraic at $\ell$ whenever $a\ge1$
and $\ell^a\le 2g-1$.
\end{enumerate}
\end{prop}
\begin{proof}
This is a localized cohomological application of the divided
powers of Moonen and Polishchuk and the Fourier criterion of
Beckmann and de Gaay Fortman
\cite[Theorem 3.7 and Proposition 3.12]{BDG30}.
We include the argument, allowing a cross pairing without a
chosen principal polarization. Assertion (i) implies (ii).
By the complementary basis formula in Section~\ref{hsquare30},
the homology class dual to $D^{[2g-1]}$ is the inverse cross
tensor up to a unit. Its divided powers for Pontryagin product
are algebraic at $\ell$ by the symmetric-power argument there.
Complementing again gives all $D^{[j]}$, up to units.
This proves (iii). Conversely, write $j=\sum d_a\ell^a$ in base
$\ell$ with $0\le j\le2g-1$. The product of $d_a$ copies of
$D^{[\ell^a]}$ for all $a$ is $D^{[j]}$ times
\[
 \frac{j!}{\prod_a((\ell^a)!)^{d_a}}.
\]
This coefficient is a unit since the valuation of $j!$ is
$(j-\sum_a d_a)/(\ell-1)$. As $D$ itself is algebraic,
(iii) yields (ii).

Finally let $P$ be the perfect matrix of the cross homology
tensor obtained in (ii). Every integral Hodge tensor in
$H_1(B)\otimes H_1(B)$ is obtained from this tensor by an
endomorphism in one factor over $\mathbb Z_{(\ell)}$.
Indeed, composing with $P^{-1}$ cancels the Hodge twist and
gives a Hodge endomorphism of the first homology lattice
localized at $\ell$. Clearing its denominator gives an integral
endomorphism commuting with the complex structure, hence a
homomorphism of complex tori and therefore of abelian varieties.
Push the cycle from (ii) forward by this map on one factor,
dividing by the cleared denominator. This realizes the cross
tensor. On one factor every alternating Hodge bivector is also
obtained in this way followed by addition if $\ell$ is odd,
since antisymmetrization followed by exterior multiplication
gives twice the bivector.

On arbitrary powers, the integral K\"unneth formula for
second homology now gives (i) by coordinate inclusions.
\end{proof}

For the fourfold only one positive power of three occurs in the range of the criterion. This reduces the test to codimension three.

\begin{cor}[A test in codimension three]\label{cubeh31}
For every $D$ as in Theorem~\ref{hcurve30}, all the conditions
there are equivalent to algebraicity of the single class
$D^{[3]}$ on $J^2$. They are also equivalent to algebraicity
of $D^{[6]}$, or to the integral Hodge conjecture in either
one of codimensions three and six on $J^2$.
\end{cor}
\begin{proof}
It suffices to work at three by Theorem~\ref{hodge29powers}.
Here $2g-1=7$, so the only prime-power test is the divided
cube. More explicitly,
\[
 (D^{[3]})^2=20D^{[6]},\qquad D\,D^{[6]}=7D^{[7]}.
\]
The coefficients are units at three, and the intersection
of $D^{[7]}$ with $D$ is a unit since it equals eight times
the degree of $D^{[8]}$. Thus each indicated class suffices,
and the converse follows from algebraicity in all degrees.
\end{proof}

\subsection{Defects detected on pairs}
For a smooth projective complex variety $Z$ let $F^r(Z)$ be
the quotient of the integral degree-$2r$ Hodge lattice by cycle
classes, and let $F_1(Z)$ be the analogous quotient for
one-cycles in homology. Put $F^r=0$ outside the dimension range.
We use no assertion that the following groups are nonzero.

\begin{thm}[All mixed powers in two ranges]\label{mixedh31}
Set $U_2=F^2(J^2)$ and $U_1=F_1(J^2)$. Each is zero or cyclic
of order three. For $Z=J^a\times S^b$ and $n=a+b$ one has
\[
 F^2(Z)\simeq U_2^{\oplus\binom n2},\qquad
 F_1(Z)\simeq U_1^{\oplus\binom n2}.
\]
In particular $U_1=0$ implies $U_2=0$. If the divided cube
in Corollary~\ref{cubeh31} is algebraic, integral Hodge holds
in both ranges on every such $Z$.
\end{thm}

\begin{proof}
All defects are three-primary by Theorem~\ref{hodge29powers}.
We may tensor with $\mathbb Z_3$, since the cokernels are
finitely generated. Throughout we take integral Hodge lattices
first and extend coefficients afterwards. Coordinate inclusions
and projections split off the parts supported on exact sets
of factors. In cohomology one uses the commuting projectors
setting a coordinate equal to the base point, and their
complements. In homology use their pushforwards instead.
These projectors preserve algebraicity. An exact support of
size one contributes nothing by Theorem~\ref{hodge29single}
and the divisor and point classes on $S$.

For curves only pairs remain, in homological bidegree $(1,1)$.
Pushforward by $u$ identifies first homology on $S$ with that
on $J$. Its inverse at three is also realized algebraically.
Indeed the correspondence lifting the odd projector in the
proof of Corollary~\ref{denomprod30} acts as the inverse on
$H^1$, and its transpose acts as the inverse on first homology.
Apply these maps separately on the pair. This proves the second
formula, including the assertion on orders by Theorem~\ref{hcurve30}.

We give details of the integral rank checks for codimension two.
Use $E$, $t$ and $b$ in the sense of Section~\ref{hsquare30},
where in the computation the letter $b$ denotes the automorphism.
Write $M=H^2(S)$ and $N=H^2(J)$, extending coefficients when needed. As in
Theorem~\ref{surf28exact}, $N$ has character zero with multiplicity
four, twelve differences $e_i-e_j$ with $i\ne j$ of multiplicity
one, and six pair sums $e_i+e_j$ with $i<j$ of multiplicity two in
$\Gamma$. In $M$ exactly the last multiplicities drop from two
to one. Indeed the rank-one off-diagonal blocks of the pairing
leave one dimension for each of the opposite pair sums.
The characters of $E^{\otimes2}$ in these three families have
multiplicities $8,2,4$, with additional characters $\pm 2e_i$.
They follow by ordering the two letters. In particular the
rational ranks in the following computations are obtained by
pairing opposite characters.

For support four the Hodge space in $E^{\otimes4}$ has dimension
\[
  4\cdot6+\binom42\cdot24+2\cdot24=216 .
\]
The terms count two identical pairs, two distinct pairs and the
two four-letter blocks. Use the three pairings of the positions
with the eight cross columns of Section~\ref{hsquare30} on each
pair. They give rank $167$ modulo three. Adjoin the alternating
four-tensors of the eight columns of $K_4$ and close under $t,b$
on each position separately. The rank is $216$. The alternating
tensors are algebraic by pulling back along addition and removing
all proper supports, exactly as in Theorem~\ref{hodge29powers},
before any character projection. Thus all classes here are
algebraic by saturation and Nakayama's lemma. A factor $S$ in
degree one makes no difference since $u^*$ is an isomorphism there.

For support three the degrees are a permutation of $(2,1,1)$.
With $J$ in the double position, exterior multiplication on
the first two letters is onto on Hodge lattices at three,
since antisymmetrization divided by two gives a Hodge section.
Multiplication is realized by a diagonal pullback. With $S$ in
that position the rational target rank is
\[
             4\cdot8+12\cdot2+6\cdot4=80.
\]
Restricting the four-position generators after multiplication
gives rank $76$ modulo three. Adjoining $[T]$ times the eight
cross divisors increases this to $80$.

On a pair the component of bidegree $(2,2)$ and the sum of
the two odd bidegrees are separated by parity. To implement
parity on $S$ use the odd projector of
Corollary~\ref{denomprod30}. For $J$ use inversion.
The following ranks are taken modulo three. Start with the
submodule $U$ of Section~\ref{hsquare30} and restrict it to
the indicated pair. In the last column adjoin $[T]$ on a
surface times any divisor on the other factor.
\[
\begin{array}{c|r|r|r|r}
 &\text{odd target rank}&\text{odd image}&
       (2,2)\ \text{image}& (2,2)\ \text{augmented}\\ \hline
 J,J&64&63&52&52\\
 S,J&40&39&38&40\\
 S,S&16&15&29&34
\end{array}
\]
The last column agrees with the respective rational ranks
$4^2+12+6m_1m_2$, where $m_i=2$ for $J$ and $m_i=1$ for $S$.
The odd target ranks follow since $H^3(J)$ has multiplicity
four for each character of $E$ and $H^3(S)$ has multiplicity
one. For the former count the three choices of a cancelling
pair avoiding the given index, and the complementary triple
of opposite letters. For the latter use duality.

For clarity we specify the finite calculations in
\path{mixed_h31.py}. They use the basis change and the elementary
columns of \path{hodge30.py}. For the four-position test
reshape a cross column as an $8$ by $8$ matrix and use tensor
products with the second index swapped successively with the
second, third and fourth positions. For every increasing
four-set in a column of $K_4$ distribute its coefficient to
the $24$ permutations with their signs. For each retained
independent column apply the two degree-one matrices in each
slot, visiting appended independent columns until the list
is exhausted. For any restriction to $S$ one may record the
result after applying $u_*$, which is a primitive injection
by Theorem~\ref{hodge29alb} and duality. Thus replace a wedge
$x$ in that factor by $xw_*$, and the additional class $[T]$
by $e_0\cdots e_5$ up to a unit. This also computes the
three-position test by replacing $e_i\otimes e_j$ in the
first two slots by $e_ie_jw_*$. In the pair table retain
the odd terms together. In each calculation divide the
leading nonzero coordinate by itself and eliminate that
coordinate in the remaining columns over $\mathbb F_3$.

It remains to check that a possible odd defect on a pair
cannot disappear under restriction to a surface. Let $P$ be
the odd Hodge lattice on $J^2$ in degree four, $P'$ the
corresponding one on a chosen pair, $r:P\to P'$ restriction
and $U_o\subset P$ the odd part of $U$. The lift of the odd
projector used above gives an algebraic section $\sigma$ of
$r$ on these lattices. Hence the kernel of $r$ reduces onto
the kernel modulo three. By the two odd columns of the
table, the reduction of $U_o$ contains this entire kernel
modulo three, since the differences of the two image ranks
equal the differences of target ranks. Applying $1-\sigma r$
to $U_o$ gives algebraic classes in $\ker r$ spanning its
reduction. Nakayama's lemma then gives algebraicity of the
kernel. The section also lifts every algebraic class of $P'$.
Thus the defect on each pair is exactly $U_2$. Summing over
exact supports proves the first formula. The final assertions
follow from Theorem~\ref{hcurve30}.
\end{proof}

The two formulas also hold after adjoining one complex projective
K3 surface as in Theorem~\ref{K3H30}, with the same $n$. For
codimension two the extra classes are exterior products involving
divisors or the point class. They are algebraic by the divisor
theorem. For curves, the extra classes consist of a point on
$Z$ times a divisor on the K3 surface. The original defects
inject by restriction at a point of the surface for codimension
two, and by projection for curves.

\section{A surface correspondence detects both defects}\label{sec:surface32}

The two groups in Theorem~\ref{mixedh31} have the same order.
The key step is to recover the first projector from part of
the addition formula for a middle class. This first step applies
in arbitrary dimension. The passage from that projector to a curve
uses the Fourier argument of \cite[Lemma~3.1 and Theorem~A]{split32}.
We give the argument with its multiplier, since cancellation of a
factor divisible by three would invalidate the application.

\subsection{The first term in the addition formula}
For a smooth projective complex variety $V$ of dimension $d$ with
torsion-free integral cohomology, a degree-zero correspondence
$Z\in\mathrm{CH}^d(V\times V)$ acts here by
\[
 T_Z(x)=(p_1)_*(\mathrm{cl}(Z)\smile p_2^*x).
\]
Here $p_i$ denotes projection onto the indicated factor.
Thus $T_Z$ acts from the second factor to the first, or
equivalently $T_Z=({}^tZ)_*$ in the pushforward convention
of Section~\ref{sec:denom30}, where the superscript $t$
exchanges the factors.
Let $\delta_{i,V}$ be the component of the diagonal class of
bidegree $(i,2d-i)$. It acts as the projection onto $H^i(V)$.
All projector identities below are identities on cohomology.
For an integral Hodge class $z$ put
$I(z)=\{n\in\mathbb Z:nz\ \text{is algebraic}\}$.

Let $B$ be a complex abelian variety of dimension $g>0$, with
addition $m_B$. For an algebraic class $x$ of codimension $r>0$
on $B$, let $\partial x$ denote the component of $m_B^*x$ of
bidegree $(1,2r-1)$. Put $\partial 1=0$. This is an integral
Hodge class by the integral K\"unneth decomposition.

\begin{prop}[Complementary classes]\label{derivative32}
For algebraic classes $x,y$ of complementary codimensions on $B$,
put $N=\int_B xy$. Then
\[
 I(\delta_{1,B})\subseteq I(\partial x)\cap I(\partial y),
 \qquad N\bigl(I(\partial x)\cap I(\partial y)\bigr)
                   \subseteq I(\delta_{1,B}).
\]
If $x=y$ and $g$ is even, one can replace $N$ in the second
inclusion by $N/2$. In this equal-class case, if $N/2$ is a unit at a prime
$\ell$, the two ideals $I(\partial x)$ and $I(\delta_{1,B})$
agree after localization at $\ell$.
\end{prop}
\begin{proof}
Act on the first factor of $m_B^*x$ by an algebraic multiple
of $\delta_{1,B}$ and act on the second by the identity.
This gives the same multiple of $\partial x$. The same argument
applies to $y$. Conversely the component of first degree one
in the pullback of the product is
\[
 (\partial x)p_2^*y+p_2^*x\,(\partial y)
   =\partial(xy)=-N\delta_{1,B}.
\]
Indeed $m_B^*[\mathrm{pt}]$ is the graph of inversion for the
origin as point, and inversion acts by $-1$ on $H^1(B)$.
This proves the second inclusion. When $x=y$ the two terms
on the left coincide. The square of a positive even-degree
class on a torus has even coefficients in the integral exterior
basis, since diagonal monomials square to zero and the remaining
terms occur twice. As cohomology is torsion-free one obtains
$(\partial x)p_2^*x=-(N/2)\delta_{1,B}$ integrally, before
testing algebraicity.
\end{proof}

\subsection{From the projector to a divided power}
The next calculation records how an integral cycle produces a
divided class without assuming the existence of any further
algebraic K\"unneth projections. We use the transform of
Mukai \cite{mukai32} in one factor.

\begin{lem}[The mixed curve component]\label{fourier32}
Let $D_B$ be a cross divisor class on $B\times B$. If
$n\delta_{1,B}$ is algebraic, then
$n^{2g-1}D_B^{[2g-1]}$ is algebraic.
\end{lem}
\begin{proof}
Use copies $B_a,B_x,B_y$ of $B$, and use the subscripts also to
indicate the factors on which a class is taken. Write a cycle
representing $n\delta_{1,B}$ on $B_a\times B_x$ as an integral
linear combination of irreducible subvarieties. Take the same
linear combination $\kappa$ of their structure sheaves in
algebraic $K_0$. The leading term formula for the Chern character
\cite[Example~15.2.16(a)]{fulton32} gives
$\mathrm{ch}_j(\kappa)=0$ for $j<g$ and
$\mathrm{ch}_g(\kappa)=n\delta_{1,B}$. Take a line bundle
$\mathcal L$ with class $D_B$ on $B_x\times B_y$ and define
\[
 \mathcal E=(p_{ay})_!
       \bigl(p_{ax}^*\kappa\otimes p_{xy}^*\mathcal L\bigr)
       \in K_0(B_a\times B_y).
\]
Here $!$ denotes the alternating sum of higher direct images.
Smoothness allows the use of finite locally free resolutions.
This class is integral. Grothendieck--Riemann--Roch
\cite[Theorem~15.2]{fulton32} and triviality of the tangent
bundle of $B$ give
\[
 \mathrm{ch}(\mathcal E)=(p_{ay})_*
       \bigl(p_{ax}^*\mathrm{ch}(\kappa)\exp(p_{xy}^*D_B)\bigr).
\]
Work temporarily in rational cohomology. An input of bidegree
$(u,v)$ contributes only in bidegree $(u,2g-v)$, since $D_B$
has bidegree $(1,1)$. The difference of the output degrees
is $2(j-g)$ for a term of $\mathrm{ch}_j(\kappa)$.
The only terms with equal output degrees therefore come from
$n\delta_{1,B}$ and yield $nD_B$ in bidegree $(1,1)$.
Indeed contraction with the entire diagonal gives $D_B$ for
the linear term of the exponential, and only the component
$\delta_{1,B}$ contributes to that contraction.

In particular every output has nonnegative difference
between its first and second degrees, since $j\ge g$. Hence
there can be no cancellation between positive and negative
differences upon taking products. For a virtual bundle the
total Chern polynomial is
\[
 c_t(\mathcal E)=\exp\!\left(
   \sum_{j\ge1}(-1)^{j-1}(j-1)!\,\mathrm{ch}_j(\mathcal E)t^j
                      \right).
\]
This follows from the splitting principle by expanding
$\log(1+at)$ on each Chern root $a$ and subtracting the
terms of the negative bundle. Degree differences add, so
the equal-bidegree part is exactly $\exp(ntD_B)$. In
$c_{2g-1}(\mathcal E)$ the other two possible bidegrees have
one factor in top degree. Subtract the exterior products of
a point with the two corresponding pushforwards under the
projections. These are algebraic integral classes, and the
subtraction leaves the desired mixed class. Torsion-freeness
turns the rational equality into the asserted integral equality.
\end{proof}

\subsection{A single surface and a trace test}
For $J$ and $S$ the projector can be moved between the two
varieties. This permits a test using an arbitrary integral
correspondence on the surface, with no prescribed cohomological
action in degree two. Define
\[
 \varepsilon(Z)=
  \operatorname{Tr}(T_Z|H^1(S,\mathbb Z))-
  \operatorname{Tr}(T_Z|H^3(S,\mathbb Z))\pmod3
        \quad (Z\in\mathrm{CH}^2(S\times S)).
\]

\begin{thm}[The common obstruction]\label{equiv32}
Each of the following conditions is equivalent to the conditions
of Theorem~\ref{hcurve30}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The class $\partial w$ is algebraic.
\item The first projector of $J$ is algebraic.
\item The first projector of $S$ is algebraic.
\item Some irreducible surface $Z\subset S\times S$ satisfies
$\varepsilon(Z)\ne0$.
\item Every integral Hodge class of codimension two on $S^2$
is algebraic.
\item Every integral Hodge class of codimension two on $J^2$
is algebraic.
\end{enumerate}
In fact $I(\partial w)=I(\delta_{1,J})=I(\delta_{1,S})$,
and their common value is either $\mathbb Z$ or $3\mathbb Z$.
Its positive generator equals $|U_2|=|U_1|$, where
$U_2=F^2(J^2)$ and $U_1=F_1(J^2)$.
\end{thm}
\begin{proof}
By Theorems~\ref{hodge29powers} and~\ref{mixedh31} we need only
test these classes at three. More explicitly, the first
theorem implies that a power of three times each class is
algebraic by clearing denominators. If a second multiple
prime to three is algebraic, an integral B\'ezout combination
gives the class itself. In particular equality of the
localized multiplier ideals at three implies equality
integrally for these classes. Proposition~\ref{derivative32}
applies to $w$ with $N/2=4$, proving the equivalence of (i)
and (ii). For a cross divisor $D$ perfect at three,
Lemma~\ref{fourier32} applied to (ii) supplies $D^{[7]}$.
Its intersection with $D$ is eight times the degree of $D^{[8]}$,
a unit at three. Indeed, in bases $x_i,y_j$ from the two
factors write $D=\sum d_{ij}x_i\wedge y_j$. The only terms
surviving in the top divided power use each row and column
once, and the alternating signs give $\pm\det(d_{ij})$.
Consequently some irreducible curve in a
representative of $D^{[7]}$ has the required intersection.
Conversely, Theorem~\ref{hcurve30} gives algebraicity of every
integral Hodge class on $J^2$, in particular of the first
projector and of $\partial w$. This also proves equivalence
with (vi), since $\partial w$ has codimension two.
Theorem~\ref{mixedh31} identifies the defects in (v) and (vi).

We detail the transport of the projector, using the convention
for $T_Z$ fixed at the start of this section. The map
$u^*:H^1(J)\to H^1(S)$ is an integral isomorphism.
For correspondences on $J\times S$ use the same projection
formula for $T_Z$ as on $S^2$, with the first projection now
landing in $J$. Let $C_{JS}=(1\times u)^*m_J^*w$ on $J\times S$ and put
$C_{SS}=(u\times u)^*m_J^*w$. Both are algebraic. Their
classes have codimension two, and $T_{C_{JS}}$ maps
$H^i(S)$ to $H^i(J)$. On $H^1(J)$ one has
\[
 T_{C_{JS}}u^*=-4\,\mathrm{id}.
\]
Indeed by the projection formula the relevant component is
$(\partial w)p_2^*w=-4\delta_{1,J}$. It follows that
$T_{C_{SS}}=u^*T_{C_{JS}}$ acts by $-4$ on $H^1(S)$.
If (iii) holds then $T_{C_{JS}}\delta_{1,S}u^*$
realizes $-4\delta_{1,J}$. Conversely the operator
$u^*\delta_{1,J}T_{C_{JS}}$ gives $-4\delta_{1,S}$.
The correspondence classes are determined by their actions by
integral duality. This proves the equivalence at three, and
also proves equality of the three ideals, since all multipliers
lost in the two directions are units at three. As $\partial w$
has order dividing three modulo cycles, the common ideal has
the asserted form.

For (iv), a cycle representing the first projector of $S$
gives trace difference eight. Additivity then gives an
irreducible component with nonzero difference. Conversely,
suppose $\varepsilon(Z)\ne0$. Over $\mathbb Z_3$ the action
of $T_Z$ on $H^1(S)$ is multiplication by an element $a$ of
the order $\mathcal O$ of Section~\ref{hsquare30} under $u^*$.
This follows from the Hodge endomorphism computation there.
The action on $H^3(S)$ is dual to the action of the transpose
on $H^1(S)$, say multiplication by $a'$ before dualizing.
Write $\bar a_0,\bar a'_0\in\mathbb F_3$ for their residues in
$\mathcal O/\mathfrak m$. Since the maximal ideal acts
nilpotently modulo three, the two integral characteristic
polynomials $P_1,P_3$ reduce to
$(X-\bar a_0)^8,(X-\bar a'_0)^8$, respectively. Their traces
differ by $8(\bar a_0-\bar a'_0)$ modulo three. The two
polynomials are therefore coprime modulo three.

The resultant is a unit in $\mathbb Z_{(3)}$. The adjugate
of the Sylvester matrix gives polynomials $a_1,a_3$ over this
ring satisfying $a_1P_1+a_3P_3=1$. By Cayley--Hamilton the
operator $a_3(T_Z)P_3(T_Z)$ acts as the identity on $H^1$
and as zero on $H^3$. Composing with the algebraic odd projector
on $S$ constructed in Corollary~\ref{denomprod30} removes
every other degree. This realizes the first projector at three,
which suffices for (iii). Finally both defect groups have order
one or three by Theorem~\ref{mixedh31}. The equivalences just
proved identify their vanishing, giving the asserted orders.
\end{proof}

This test excludes a specific class of constructions. Each
automorphism of $S$ acts on $H^1$ by a unit of $\mathcal O$.
Its transpose acts by the inverse unit, with the same residue
since $\mathbb F_3^\times$ has order two. A product of two
cycles on the separate factors has zero action in both odd
degrees. The condition of equal residues is preserved by sums,
compositions and transposition. Thus no correspondence obtained
from these graphs and product cycles by those operations can
give the required trace difference.

\subsection{An intersection test on the surface square}
The trace test also has an intersection-theoretic form.
Write $P=\delta_{1,S}+\delta_{3,S}$ for the odd projector,
which is algebraic over $\mathbb Z_{(3)}$ by
Corollary~\ref{denomprod30}. For $Z$ as above write
$\Gamma_Z=P\circ\mathrm{cl}(Z)\circ P$ for its odd part under
composition of correspondences. Write
$\langle U,V\rangle=\int_{S^2}UV$ for the intersection pairing.

\begin{cor}[One missing direction in the odd pairing]\label{gramh32}
The conditions of Theorem~\ref{equiv32} are equivalent to the
existence of an irreducible surface $Z\subset S^2$ such that
\[
 \det\begin{pmatrix}
 \langle P,P\rangle&\langle P,\Gamma_Z\rangle\\
 \langle P,\Gamma_Z\rangle&\langle\Gamma_Z,\Gamma_Z\rangle
 \end{pmatrix}\not\equiv0\pmod3 .
\]
The pairing modulo three on the span of algebraic odd parts
has rank two in this case and rank one otherwise. The pairing
on the entire odd Hodge lattice always has rank two modulo three.
\end{cor}
\begin{proof}
By duality the two odd bidegrees act independently on $H^1$
and $H^3$. For an odd Hodge class write $(a,b)$ for the two
residues obtained as in the proof of Theorem~\ref{equiv32},
using the transpose to read the action on $H^3$. For a second
class write $(c,d)$. Their intersection is the alternating trace
of the first operator composed with the transpose of the second.
Indeed for classes $x\otimes y$ and $z\otimes t$ of complementary
bidegrees $(i,4-i)$ and $(4-i,i)$ the integral is
$(-1)^i(\int_S xz)(\int_S yt)$. The product of the two
integrals is the trace of the composition on $H^i$, by the
rank-one formula for the two operators. Other bidegrees
do not pair. Both degrees here are odd, so reduction gives
$-8(ad+bc)$. In particular $(1,1)$ from $P$ has square
$-16$, a unit, and the determinant in the statement reduces to
\[
                 -64(a-b)^2=-\varepsilon(Z)^2
                         \quad\text{in }\mathbb F_3 .
\]
The two separate projectors give the coordinate vectors in
the full Hodge lattice. The algebraic span contains the
diagonal and reaches both dimensions precisely when the
determinant is nonzero for some $Z$. If a linear combination
has unequal residues then one irreducible component does as
well. This proves both rank assertions.
\end{proof}

\subsection{The action on all pairs}
The pair formulas can now be made functorial. Set
$V_n=\mathbb F_3^n$. A homomorphism $f:J^n\to J^m$ is given by
a matrix of endomorphisms. Reducing its entries through
$\mathcal O/\mathfrak m$ gives a matrix $M_f:V_n\to V_m$.
We use $V_n^\vee$ for the dual of $V_n$ and $M_f^\vee$ for the dual
map. The endomorphism ring acts on cohomology by pullback. Its
commutativity makes the residue convention independent of the
order of composition.

\begin{cor}[Exterior squares of the residue action]\label{exterior32}
The identifications
\[
 F^2(J^n)\simeq U_2\otimes_{\mathbb F_3}\bigwedge^2 V_n^\vee,
 \qquad F_1(J^n)\simeq U_1\otimes_{\mathbb F_3}\bigwedge^2 V_n
\]
can be chosen so that $f^*$ acts by $1\otimes\bigwedge^2 M_f^\vee$
and $f_*$ by $1\otimes\bigwedge^2 M_f$, respectively.
In the nonzero case the two representations are dual after
identifying the one-dimensional coefficient spaces as duals.
\end{cor}
\begin{proof}
It suffices to treat the case of nonzero defect. Then $\partial w$
generates $U_2$ by Theorem~\ref{equiv32}. Pull it back by a pair
of maps $p,q:J^n\to J$. The resulting class modulo algebraic
classes is additive in $p$, since its first degree is one.
Interchanging the two maps negates the class. In fact
$\partial w$ plus its interchange is the odd part in the first
factor of $m_J^*w$, which is algebraic at three by applying
$(1-[-1]^*)/2$ there. This proves additivity in $q$ as well.
The class is alternating because two is invertible on the defect.

Acting on the first factor with an endomorphism therefore gives
a unital ring map from $\operatorname{End}(J)$ into
$\operatorname{End}_{\mathbb F_3}(U_2)=\mathbb F_3$.
It factors through reduction modulo three, and that quotient
is local by the calculation of $\mathcal O$. Indeed the
generators $t,b$ used there come from actual endomorphisms,
so completion of $\operatorname{End}(J)$ gives $\mathcal O$.
The map must be the residue map. By interchange this holds
also for the second factor. Expansion in the coordinate
projections now gives exactly the two-row minors of $M_f$.
The coordinate pairs give a basis by Theorem~\ref{mixedh31}.

For curves the cross tensor modulo algebraic classes is
$\mathcal O/\mathfrak m$ by the residue calculation of
Section~\ref{hsquare30} in the nonzero case. Interchange
negates its generator because the perfect form $G$ there is
symmetric and the two homology degrees are odd. Pushforward
acts on the two entries by multiplication and its conjugate,
which have the same residue. Expanding the action on first
homology and taking the exterior square gives the two-column
minors of $M_f$. Terms on a single factor are algebraic by
Theorem~\ref{hodge29single}. This proves the second formula.
\end{proof}

\section{Limitations and open problems}\label{s:open}
A cohomological section with multiplier three does not establish a
splitting in Chow motives. The product argument after inverting
three does not prove integral Hodge for arbitrary powers at three.
The required curve in Theorem~\ref{hcurve30} is not constructed.
Theorem~\ref{equiv32} proves equality of the two orders.

\paragraph{Question on the square.}
Does there exist an irreducible surface $Z\subset S^2$
with $\varepsilon(Z)\ne0$? Equivalently, is the common order
of $U_2$ and $U_1$ one or three? The automorphism graphs and
products excluded in Section~\ref{sec:surface32} do not exhaust
all correspondences.

\paragraph{Question on powers.}
What is the least positive multiplier for a section in degree
$k$ on $S^b$ for $b>1$? The upper bound in
Corollary~\ref{denomprod30} need not be attained by the
obstruction coming from a single surface.

\section{Code and reproducibility}\label{s:code}
Zenodo hosts the software and reference outputs
\cite{zen32b}. The persistent identifier is
\href{https://doi.org/10.5281/zenodo.25852265}{10.5281/zenodo.25852265}.
The file \path{programs.csv} maps each article to its programs.
The programs below are in \path{calculos}. The command \path{python -B calculos/trace_hodge32.py} reproduces the trace and pairing tests.

In the companion calculations, \path{aux28cert.py} checks the nodes
and the trace. The independent finite check in \path{nodes_cpu28.py}
compares the factored equations with \path{nodes_gpu28.py}.
The scripts \path{surf28.py}, \path{exact28.py} and \path{hodge29.py}
verify the reference class, the pencil pairing and the lattice
indices. The program \path{section30.py} computes the exterior
coproduct, the three minors and the divisor correction using
exact Python integers and SymPy. The exterior calculations for
the square use \path{hodge30.py} and \path{glued27.py}.
The independent support calculations in \path{mixed_h31.py}
import those basis computations and \path{surf28.py}. They
verify the ranks of the generators in Theorem~\ref{mixedh31}
by exact elimination over the field with three elements. Run
the program in that directory with Python, NumPy and assertions
enabled. The program \path{trace_hodge32.py} checks the
sign of the action $-4\,\mathrm{id}$, the residue and nilpotence
calculation on all $3^8$ elements of $\mathcal O/3\mathcal O$,
and the determinant formula of Corollary~\ref{gramh32}.
It uses the same geometric class as \path{surf28.py}.
None of the finite computations establishes the existence of
the missing curve or a surface with unequal traces.

\section*{Provenance and review}
ChatGPT and Codex assisted with mathematical development, literature searches, computation, writing and editing. The arguments are offered for independent review. No formal verification, complete human certification or assertion of priority is implied.

\end{document}